\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,62,102}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={One-shot quantum interactive compression and state redistribution via analytic modular flows},
  pdfauthor={Shiwei Chen},
  pdfsubject={Quantum communication complexity, quantum information complexity, interactive compression, and one-shot state redistribution},
  pdfkeywords={quantum communication complexity, quantum information complexity, interactive compression, one-shot quantum state redistribution, analytic modular flows, entanglement catalysis, memoryless quantum protocols}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\QIC}{\operatorname{QIC}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\braket}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title{\bfseries\LARGE One-shot quantum interactive compression and state\\
redistribution via analytic modular flows}
\author{Shiwei Chen\\[3pt]
  \small Nanjing Tech University, Nanjing 211816, China\\
  \small \href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
  \quad \small \href{https://orcid.org/0009-0001-2523-700X}{ORCID 0009-0001-2523-700X}}
\date{\normalsize December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $f\colon\cX\times\cY\to\{0,1\}$ be a finite total Boolean function
computed by a finite-dimensional interactive quantum protocol $\Pi$ using
$r\ge 1$ prescribed messages of arbitrary dimension, arbitrary finite
prior entanglement, and arbitrary private quantum memory, with
worst-prior full quantum information cost $I=\sup_\mu I_\mu(\Pi)$.
We prove that if $\Pi$ computes $f$ exactly or with worst-case error at
most $1/100$, then the two-party entanglement-assisted quantum
communication complexity of $f$ satisfies
\[
  Q^*_{1/3}(f)\ \le\ O\big(r(1+I)\log(2+r)\big),
\]
with no dependence on the ambient message dimensions, private memory
sizes, or private-coin entropy. For a single fixed input purification and
target purified distance $\delta\in(0,1]$, the same construction
simulates $\Pi$ using $O(r(1+I_\mu)\delta^{-2}\log(2+r/\delta))$ qubits.
Specializing to $r=1$ at fixed positive error yields a one-shot quantum
state redistribution protocol of cost $O_\delta(1+I(C:R\mid B))$,
establishing an existence bound related to the question in Anshu,
Bab Hadiashar, Jain, Nayak, and Touchette. The proof bypasses substate
and convex-split inequalities entirely: it controls the product of all
$r$ transfers through a single contractive analytic strip function of
noncommuting modular flows, localizes its Fourier spectrum with a smooth
cosine-power window, implements canceling positive and negative
conditional entropies by an uncommunicated shift of a finite entangled
catalyst, and compresses each transfer into one forward message via a
fourth-root random phase code.

In parallel, we develop a second compression mechanism based on a
noncommuting spectral reduction and a coherent variable-length two-way
packet network. For arbitrary memory it yields
$Q^*_{1/3}(f)\le O((r+B_{\mathrm{spec}})\sqrt{r}\log^3(2+r+B_{\mathrm{spec}}))$ with
$B_{\mathrm{spec}}=\sup_\mu(I_\mu+N_\mu)$, where $N_\mu$ is a nonnegative spectral
surcharge that equals the conditional transcript entropy for coherent
classical private-coin trees. For pure memoryless exact protocols and
their finite public mixtures, suffix restart removes the round count
completely and gives $Q^*_{1/3}(f)\le O((1+I)^{3/2}\log^3(2+I))$,
accompanied by an elementary $O((1+I)^2)$ proof and an $\Omega(d^{3/2})$
lower bound on the expected squared internal norm for sketch-independent
reciprocal packet weights.
Finally, we record explicit counterexamples showing the failure of
Lemma~4 in the withdrawn preprint \arxiv{1409.4391v1}, the
unboundedness of $N_\mu$ relative to $I_\mu$, and the failure of
message-only restart with an unchanged suffix when the receiver has
discarded informative memory.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Can an interactive quantum protocol with small quantum information cost be
compressed into a low-communication protocol in the one-shot regime?
In the asymptotic amortized setting, Touchette~\cite{Touchette} studies
amortized quantum communication at a fixed input state, while
Desruisseaux, Ducharme, Padda, and Touchette~\cite{DDPT} give a
prior-free asymptotic simulation on classical inputs (simulating $j$
rounds in $j+1$ rounds). On the negative side in the single-copy regime,
Anshu, Touchette, Yao, and Yu~\cite{ATYY} proved an exponential
separation between distributional quantum communication and classical
information cost, and Chen~\cite{ChenQDS} gives a prior-free quantum
separation on total Boolean functions (a randomized counterpart appears
in~\cite{ChenCDS}). On the positive side, the general prior-free one-shot
compression bound of Braverman, Garg, Ko, Mao, and
Touchette~\cite{BGKMT} scales exponentially as
$Q^*_{1/3}(f)\le 2^{O(\QIC_{1/3}(f)+1)}$. Meanwhile, an early bounded-round
one-shot compression claim in~\cite{Touchette1409} was formally withdrawn
on December~31, 2020 due to a flaw in its substate lemma (explicitly
disproved in Section~\ref{sec:boundaries}). We address the associated
existence problem for one-shot redistribution with communication
controlled by the conditional mutual information $I(C:R\mid B)$
(cf.~\cite[Section~4]{ABHJNT}).

We prove dimension-free communication bounds for the two settings below.
Throughout, $\log$ denotes the base-$2$ logarithm and $\ln$ the natural
logarithm. Here $Q^*_\varepsilon(f)$ is the minimum worst-case number of
communicated qubits with free finite prior entanglement, a prescribed
schedule, and Bob outputting $f(x,y)$ with error at most $\varepsilon$ on
every input $(x,y)\in\cX\times\cY$. We use trace distance
$D_{\mathrm{tr}}(\rho,\sigma)=\frac{1}{2}\|\rho-\sigma\|_1$ and purified
distance $P(\rho,\sigma)=\sqrt{1-F(\rho,\sigma)^2}$, where
$F(\rho,\sigma)=\|\sqrt{\rho}\sqrt{\sigma}\|_1$ is the root fidelity.
We model a finite classical input pair $(x,y)\in\cX\times\cY$ distributed
according to a prior $\mu$ by the global purification
$\ket{\xi_\mu}=\sum_{x,y}\sqrt{\mu(x,y)}\ket{x,y}_{XY}\ket{x,y}_R$
tensored with an arbitrary finite-dimensional shared pure state, and we
dilate all local operations of Alice and Bob into isometries while
retaining all workspace. At transfer $t\in\{1,\dots,r\}$ we write
$A,C,B'$ in sender, travelling message, receiver order (excluding $C$
from $A$ and $B'$). By global purity of the joint state on $ACB'R$, the
full quantum information cost (QIC) charged at transfer $t$ is
\begin{equation}\label{eq:qic-def}
  I_\mu^{(t)}\ =\ I(C:R\mid B')\ =\ H(C\mid A)+H(C\mid B'),
  \qquad
  I_\mu(\Pi)\ =\ \sum_{t=1}^r I_\mu^{(t)},
\end{equation}
and the worst-prior full quantum information cost of $\Pi$ is
$I=\sup_\mu I_\mu(\Pi)$. We use the full (unhalved) normalization;
the cost of~\cite{Touchette} is $I/2$.

\subsection{Main theorems}

Our first result removes all dependence on message
dimensions, private memory sizes, and private-coin entropy at near-linear
round overhead.

\begin{theorem}[General one-shot interactive compression]\label{thm:main-modular}
Let $f\colon\cX\times\cY\to\{0,1\}$ be a finite total Boolean function,
and let $\Pi$ be a finite-dimensional interactive quantum protocol with
$r\ge 1$ prescribed messages of arbitrary dimension, arbitrary finite
initial entanglement, and arbitrary private quantum memory, with
worst-prior full quantum information cost $I=\sup_\mu I_\mu(\Pi)$. If
$\Pi$ computes $f$ either exactly or with worst-case error at most
$\varepsilon_0\le 1/100$, then
\begin{equation}\label{eq:bound-modular}
  Q^*_{1/3}(f)\ \le\ O\big(r(1+I)\log(2+r)\big).
\end{equation}
The simulating protocol preserves the message schedule of $\Pi$, sending
one forward quantum packet of $O((1+I)\log(2+r))$ qubits per original
transfer, and requires only Bob to output the answer.
\end{theorem}

The construction behind Theorem~\ref{thm:main-modular} uses no classical
input structure until the final minimax step. Applying it directly to a
single known input purification yields a one-shot simulation and state
redistribution theorem parameterized by the exact conditional mutual
information.

\begin{corollary}[Fixed-prior simulation and one-shot state redistribution]\label{cor:qsr}
Let $\Pi$ be an $r$-message ($r\ge 1$) finite-dimensional isometric
quantum protocol acting on a fixed pure state $\ket{\xi}$ of $A_0B_0R$
with full quantum information cost $I_\mu=\sum_{t=1}^r I(C_t:R\mid B'_t)$,
and let $\delta\in(0,1]$. There exists a finite-entanglement interactive
quantum protocol using the same $r$ message directions and total
communication
\[
  O\big(r(1+I_\mu)\delta^{-2}\log(2+r/\delta)\big)
\]
whose final state reduced to the protocol registers and untouched
reference $R$ lies within purified distance $\delta$ of the ideal output
of $\Pi$ on $\ket{\xi}$. In particular, for $r=1$ and any fixed
$\delta\in(0,1]$, every pure state $\ket{\psi}_{RACB}$ admits a one-shot
quantum state redistribution protocol transmitting $C$ from Alice ($AC$)
to Bob ($B$) with communication
\[
  O_\delta\big(1+I(C:R\mid B)\big).
\]
\end{corollary}

Corollary~\ref{cor:qsr} gives a one-shot redistribution protocol with
cost $O_\delta(1+I(C:R\mid B))$ at each fixed positive error. Anshu et
al.~\cite[Section~4, Eq.~(4.1)]{ABHJNT} ask about the cost of their
particular protocol; our result leaves their protocol and the value
of~\cite[Eq.~(4.1)]{ABHJNT} open. The full error dependence here is
$O((1+I(C:R\mid B))\delta^{-2}\log(2+1/\delta))$. For each $0<p<1$ and
sufficiently small $\delta>0$, Anshu et al.~\cite[arXiv v3,
Theorem~5.3]{AGHY} exhibit an error-dependent state requiring expected
communication at least $I(C:R\mid B)\delta^{-p}$ in their model.

To handle protocols with arbitrarily many rounds, we introduce a second
compression mechanism built from a noncommuting spectral reduction and a
coherent variable-length two-way packet network. For a transfer with side
$S\in\{A,B'\}$, let $(p_i,u_i)$ and $(q_j,v_j)$ be the positive eigenpairs
of $\rho_{SC}$ and $\rho_S\otimes I_C$, respectively, and define the
joint law $w_{ij}=p_i|\braket{u_i}{v_j}|^2$ together with
\begin{equation}\label{eq:h-n-def}
  h_{SC}\ =\ \E_w\log^+(q_j/p_i),\qquad
  n_{SC}\ =\ \E_w\log^+(p_i/q_j),
  \qquad \log^+ z=\max(0,\log z).
\end{equation}
Then $H(C\mid S)=h_{SC}-n_{SC}$ identically. Putting
$N_\mu=\sum_{t=1}^r(n_{A_tC_t}+n_{B'_tC_t})\ge 0$ gives
$\sum_{t,S}h_{SC}=I_\mu+N_\mu$. We write
$B_{\mathrm{spec}}=\sup_\mu(I_\mu+N_\mu)$.

\begin{theorem}[Spectral-surcharge interactive compression]\label{thm:spectral-sieve}
Let $f\colon\cX\times\cY\to\{0,1\}$ be computed exactly by a
finite-dimensional interactive quantum protocol $\Pi$ with $r\ge 1$
messages of arbitrary dimension, arbitrary initial entanglement, and
arbitrary private memory, and set $B_{\mathrm{spec}}=\sup_\mu(I_\mu+N_\mu)$. Then
\begin{equation}\label{eq:bound-sieve}
  Q^*_{1/3}(f)\ \le\ O\big((r+B_{\mathrm{spec}})\sqrt{r}\log^3(2+r+B_{\mathrm{spec}})\big).
\end{equation}
In particular, if for every prior $\mu$ and every transfer both
message-side marginals satisfy the operator order
$\rho_{SC}\preceq\rho_S\otimes I_C$ (for instance, when they are
separable across $S:C$, without assuming commutativity), then
$N_\mu\le 2r$ uniformly in $\mu$ and
$Q^*_{1/3}(f)\le O((r+I)\sqrt{r}\log^3(2+r+I))$.
\end{theorem}

When $N_\mu=O(r+I)$ uniformly in $\mu$ and $r$ grows comparably to $I$,
Theorem~\ref{thm:spectral-sieve} improves the $r$-dependence of
Theorem~\ref{thm:main-modular} from $r(1+I)$ to $(r+I)\sqrt{r}$ up to
logarithms. More importantly, for \emph{pure memoryless} exact protocols
--- where a single travelling quantum register passes back and forth
under input-controlled local isometries, with only classical inputs and
an optional common public seed retained behind --- we have $N_\mu=0$
directly and suffix restart eliminates the round count $r$ altogether.

\begin{theorem}[Round-independent memoryless compression]\label{thm:memoryless}
Let $f\colon\cX\times\cY\to\{0,1\}$ be computed exactly by a pure
memoryless quantum protocol $\Pi$ (or a finite public mixture of such
protocols) with a finite schedule and worst-prior full quantum
information cost $I=\sup_\mu I_\mu(\Pi)$, with no restriction on the
number or dimensions of the messages. Then
\begin{equation}\label{eq:bound-memoryless}
  Q^*_{1/3}(f)\ \le\ O\big((1+I)^{3/2}\log^3(2+I)\big).
\end{equation}
Moreover, an elementary argument without the packet network already gives
$Q^*_{1/3}(f)\le O((1+I)^2)$, whereas the unpruned reciprocal-weight
packet construction with the conditional-density filters admits an
$\Omega(d^{3/2})$ lower bound on the expected squared internal norm on a
$2d$-message rare-address family of cost $I=\Theta(d)$.
\end{theorem}

Together, Theorems~\ref{thm:main-modular}--\ref{thm:memoryless} impose
necessary conditions on any attempt to witness super-quadratic or
exponential separations between $Q^*_{1/3}(f)$ and the exact prior-free
quantum information optimum $\QIC_0(f)=\inf_{\Pi}\sup_\mu I_\mu(\Pi)$
(where the infimum runs over finite-dimensional exact protocols for $f$).

\begin{corollary}[Round thresholds for super-quadratic separations]\label{cor:thresholds}
Along any family of finite total Boolean functions with
$J=\QIC_0(f)\to\infty$, let $\Pi$ be any exact finite-dimensional
protocol for $f$ with $I=\sup_\mu I_\mu(\Pi)\le J+1$.
\begin{enumerate}
  \item If $Q^*_{1/3}(f)\ge J^{2+\delta}$ for fixed $\delta>0$, then
        the number of messages $r$ of $\Pi$ must satisfy
        $r=\Omega_\delta(J^{1+\delta}/\log(2+J))$.
  \item If $Q^*_{1/3}(f)\ge 2^{\Omega(J^c)}$ for fixed $c>0$, then
        $r\ge 2^{\Omega(J^c)}$.
  \item If the witness $\Pi$ above is pure memoryless or a finite public
        mixture of such protocols, then
        $Q^*_{1/3}(f)=O((1+J)^{3/2}\log^3(2+J))$.
\end{enumerate}
\end{corollary}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Setting and resource & Communication upper bound & Scope and mechanism \\
\midrule
General $r$-message protocol, exact or $\varepsilon_0\le 1/100$ (Theorem~\ref{thm:main-modular}) & $O(r(1+I)\log(2+r))$ & Arbitrary memory, entanglement, private coins; analytic modular flow + catalyst shift + 4th-root phase code \\
Fixed-prior $\delta$-simulation / one-shot QSR (Corollary~\ref{cor:qsr}) & $O(r(1+I_\mu)\delta^{-2}\log(2+r/\delta))$; $O_\delta(1+I(C:R\mid B))$ at $r=1$ & Fixed purification $\ket{\xi}$, purified distance $\delta$; no classical input structure needed \\
General $r$-message exact protocol with spectral surcharge $B_{\mathrm{spec}}$ (Theorem~\ref{thm:spectral-sieve}) & $O((r+B_{\mathrm{spec}})\sqrt{r}\log^3(2+r+B_{\mathrm{spec}}))$ & Noncommuting spectral reduction + two-way variable-length packet network + coherent tick simulation \\
Pure memoryless exact protocol, any $r$ (Theorem~\ref{thm:memoryless}) & $O((1+I)^{3/2}\log^3(2+I))$ and elementary $O((1+I)^2)$ & Uniform suffix restart on last $O(1+I)$ transfers; $3/2$ is sharp for expected squared internal norm \\
\bottomrule
\end{tabular}
\caption{Summary of one-shot compression bounds proved in this paper. Each bound uses one protocol $\Pi$; the fixed-state row uses its cost on that state, and the worst-case rows use the indicated suprema over priors, with no ambient dimension factor.}
\label{tab:summary}
\end{table}

\subsection{Relation to prior work and open boundaries}

\emph{Interactive compression and state redistribution.}
For a fixed input state, Touchette~\cite[arXiv, Definition~8, Theorem~2
and Lemma~2]{Touchette} gives an amortized simulation upper bound for a
fixed protocol and an equality for optimized channel tasks, in the
half-normalized convention. For classical inputs, Desruisseaux et
al.~\cite[Theorem~7]{DDPT} give a prior-free asymptotic quantum
simulation, with a $(j+1)$-round simulation of $j$ rounds. See Padda and
Touchette~\cite{PT} for classical communication. Touchette's withdrawn
preprint~\cite[v1, Lemma~6]{Touchette1409} claimed an
$O(r^2(I+r)/\Delta^2)$ simulation at error $\Delta$. Bab
Hadiashar~\cite[pp.~18 and~40]{BabHadiasharThesis} notes a proof error;
the withdrawal notice identifies the substate step, and
Proposition~\ref{prop:lemma4-ce} gives a counterexample to Lemma~4. For
one-shot redistribution, Berta et al.~\cite{BCT} use smooth conditional
entropies, while Anshu et al.~\cite{AJW,ABHJNT} give bounds involving
max-relative and hypothesis-testing divergences.

Write $\QIC_\varepsilon(f)$ for the infimum of the worst-prior full cost
over protocols with worst-case error at most $\varepsilon$. Braverman et
al.~\cite[arXiv, Corollary~5.8]{BGKMT} obtain
$Q^*_{1/3}(f)\le 2^{O(1+\QIC_{1/3}(f))}$ up to normalization and output
convention. Yao and Zhou~\cite[Theorems~1.1--1.2]{YZ} give an
$\Omega(1/r)$ information lower bound for $\mathrm{AND}$ under the
uniform prior on its three zero inputs and an $\Omega(n/r)$ communication
lower bound for disjointness. Our bound~\eqref{eq:bound-modular} is
polynomial in the message count and information of one qualifying
witness; when $r=2^{o(I)}$ it is $2^{o(I)}$ as $I\to\infty$.
Chen~\cite{ChenQDS} gives total functions with unbounded
$Q^*_{1/3}(f)/\QIC_0(f)$, and Corollary~\ref{cor:thresholds} constrains
the rounds and excludes pure memoryless protocols among the
near-minimizing witnesses of such a super-quadratic gap.

\emph{Analytic interpolation, entanglement embezzlement, and transducers.}
Our analytic modular-flow product~\eqref{eq:G-def} recalls the complex
interpolation approach to recovery inequalities of Sutter, Berta, and
Tomamichel~\cite{SBT}, while the finite entangled shift register $\chi$
is inspired by entanglement embezzlement~\cite{vDH} and entanglement
spread~\cite{Harrow}. Combining all $r$ transfers into one contractive
analytic strip function $F_\lambda(z)$ avoids an $r$-fold error blowup at
the analytic step, while fourth-root random phase codes decouple the
entanglement shift from communication. For the packet network in
Sections~\ref{sec:spectral}--\ref{sec:network}, the abstract perturbed
transducer error bound~\eqref{eq:transducer-err} adapts the execution of
Belovs, Jeffery, and Yolcu~\cite[Theorems~5.5 and~12.1]{BJY}. Our
contribution there is to realize those catalytic vectors spatially across
two distant laboratories with coherently routed variable-length packets,
a noncommuting two-sided spectral reduction, an explicit internal-norm
certificate, and suffix restart for memoryless protocols (complementing
earlier work on memoryless protocols by Chailloux, Kerenidis, and
Lauri\`ere~\cite{CKL}, Lauri\`ere and Touchette~\cite{LT}, and Buhrman
et al.~\cite{BuhrmanMem}).

\emph{What remains open.}
Theorem~\ref{thm:main-modular} still transmits one code per original
message, so unrestricted polynomial compression of arbitrary long-memory
protocols (removing $r$ from~\eqref{eq:bound-modular}), as well as the
existence of a super-quadratic separation between $Q^*_{1/3}(f)$ and
$\QIC_0(f)$, are not settled by these bounds. In every bound of this
paper, the parameters $r,I,B_{\mathrm{spec}}$ refer to the \emph{same}
witnessing protocol $\Pi$; one may not combine the round count of one
protocol with the information cost of another.

\section{Preliminaries, spectral cost, and minimax}\label{sec:prelim}

\subsection{Protocol model and cut notation}\label{sec:model}

Let $f\colon\cX\times\cY\to\{0,1\}$ be a finite total Boolean function.
A finite-dimensional interactive quantum protocol $\Pi$ with $r\ge 1$
messages consists of a prescribed sequence of transmission directions
(Alice-to-Bob or Bob-to-Alice), an initial finite-dimensional shared pure
state $\ket{\psi_0}$ independent of $(x,y)$, and finite-dimensional local
isometries applied by Alice and Bob between transfers, with all workspace
retained. On classical inputs distributed according to a prior $\mu$ on
$\cX\times\cY$, we initialize the purified global state
$\ket{\xi_\mu}=\sum_{x,y}\sqrt{\mu(x,y)}\ket{x}_X\ket{y}_Y\ket{x,y}_R\ket{\psi_0}$,
where Alice holds $X$ and her half of $\ket{\psi_0}$, Bob holds $Y$ and
his half of $\ket{\psi_0}$, and $R$ is an untouched reference register.
Local operations are controlled by the classical input registers without
erasing them. At the end of $\Pi$, Bob holds a single-qubit answer
register whose computational-basis measurement yields $f(x,y)$ with
probability $1$ (in the exact case) or at least $1-\varepsilon_0$ on
every $(x,y)$ (in the bounded-error case). The $2$-norm denotes the
Euclidean norm on vectors and the Hilbert--Schmidt norm on matrices; we
denote the operator norm by $\|\cdot\|_\op$.

At a given transfer $t\in\{1,\dots,r\}$, we denote the sender's retained
system (excluding the travelling message) by $A$, the travelling message
register by $C$, and the receiver's retained system by $B'$. When
$S\in\{A,B'\}$, $\rho_{SC}$ and $\rho_S=\Tr_C\rho_{SC}$ denote the
corresponding reduced states of the global pure state at cut $t$. Because
the global state on $ACB'R$ is pure, $H(C\mid B'R)=-H(C\mid A)$ and
hence~\eqref{eq:qic-def} holds. Grouping any consecutive block of
same-direction messages that have no intervening receiver action needed
to produce later pieces preserves $I_\mu(\Pi)$ by the chain rule for
conditional mutual information; in particular, a multiqubit register sent
as a single unit has the same information charge as sending its qubits
sequentially.

\subsection{Spectral decomposition of conditional entropy}\label{sec:spec-cost}

Fix a transfer and a side $S\in\{A,B'\}$. Let $(p_i,u_i)$ be the
positive eigenpairs of $\rho_{SC}$ and $(q_j,v_j)$ the positive
eigenpairs of $\rho_S\otimes I_C$, listed with multiplicity. On
$\ker(\rho_S)\otimes\cH_C$, the partial trace over $C$ of the diagonal
block of $\rho_{SC}$ vanishes, so positivity forces the entire block row
and column to vanish; thus $\operatorname{supp}(\rho_{SC})\subseteq
\operatorname{supp}(\rho_S\otimes I_C)$. Consequently
$w_{ij}=p_i|\braket{u_i}{v_j}|^2$ defines a probability distribution with
marginals $\sum_j w_{ij}=p_i$ and
$\sum_i w_{ij}=\bra{v_j}\rho_{SC}\ket{v_j}$. After grouping equal
eigenvalues, the mass at $(p,q)$ is $p\Tr(P_p Q_q)$, where $P_p,Q_q$ are
the corresponding spectral projections; this grouped law and hence
$h_{SC},n_{SC}$ are basis independent. Expanding
$\E_w\log(q_j/p_i)$ yields
\[
  \E_w\log(q_j/p_i)
  \ =\ \Tr(\rho_{SC}\log(\rho_S\otimes I_C)) - \Tr(\rho_{SC}\log\rho_{SC})
  \ =\ H(C\mid S).
\]
Splitting $\log(q_j/p_i)=\log^+(q_j/p_i)-\log^+(p_i/q_j)$ immediately
gives $H(C\mid S)=h_{SC}-n_{SC}$ for the nonnegative quantities in
\eqref{eq:h-n-def}, and summing over both sides and all $r$ transfers
gives $\sum_{t,S}h_{SC}=I_\mu(\Pi)+N_\mu$.

\begin{lemma}[Reduction order bounds the negative spectral part]\label{lem:red-order}
Whenever $\rho_{SC}\preceq\rho_S\otimes I_C$ (in particular, whenever
$\rho_{SC}$ is separable across $S:C$), one has $n_{SC}\le 1$, without
assuming that $\rho_{SC}$ commutes with $\rho_S\otimes I_C$.
\end{lemma}

\begin{proof}
Set $Q=\rho_S\otimes I_C$ and restrict to $\operatorname{supp}(Q)$. Since
$\rho_{SC}\preceq Q$, we have $Q^{-1/2}\rho_{SC}Q^{-1/2}\preceq I$, so
squaring gives $Q^{-1/2}\rho_{SC}Q^{-1}\rho_{SC}Q^{-1/2}\preceq
Q^{-1/2}\rho_{SC}Q^{-1/2}$, and conjugating by $Q^{1/2}$ yields
$\rho_{SC}Q^{-1}\rho_{SC}\preceq\rho_{SC}$. By concavity of $\log$,
\[
  n_{SC}
  \ \le\ \E_w\log(1+p_i/q_j)
  \ \le\ \log\big(1+\E_w(p_i/q_j)\big)
  \ =\ \log\big(1+\Tr(\rho_{SC}Q^{-1}\rho_{SC})\big)
  \ \le\ \log 2\ =\ 1.
\]
For a separable state $\rho_{SC}=\sum_k \alpha_k\sigma_{S,k}\otimes\tau_{C,k}$,
each $\tau_{C,k}\preceq I_C$ gives
$\rho_{SC}\preceq(\sum_k\alpha_k\sigma_{S,k})\otimes I_C=\rho_S\otimes I_C$.
\end{proof}

\subsection{Minimax reduction from distributional to worst-case error}\label{sec:minimax}

All three of our compression theorems first build, for an arbitrary fixed
prior $\mu$ on $\cX\times\cY$, a finite-entanglement interactive quantum
protocol $\Sigma_\mu$ obeying a single prior-independent communication
cap $C_{\max}$ and a common message schedule, whose average error under
$\mu$ is strictly below $21/64$. The following elementary lemma converts
this family into a single worst-case protocol of error below $1/3$.

\begin{lemma}[Finite-entanglement minimax]\label{lem:minimax}
Let $f\colon\cX\times\cY\to\{0,1\}$ be a finite total Boolean function
and let $C_{\max}\in\N$ and a fixed finite list of directions and padded
register widths with total width at most $C_{\max}$ be given. Suppose
that for every probability distribution $\mu$ on $\cX\times\cY$ there
exists a finite-dimensional entanglement-assisted quantum protocol
$\Sigma_\mu$ following that schedule with communication at most
$C_{\max}$ qubits (whose auxiliary entanglement dimension may depend on
$\mu$) such that its average error under $\mu$ is at most $21/64$. Then
there exists a single finite-dimensional entanglement-assisted quantum
protocol following the same schedule with communication at most
$C_{\max}$ qubits whose worst-case error on every $(x,y)\in\cX\times\cY$
is strictly less than $1/3$.
\end{lemma}

\begin{proof}
Let $N=|\cX||\cY|$. Each admissible finite-entanglement protocol $\Sigma$
following the prescribed schedule with communication at most $C_{\max}$
induces an error vector $e(\Sigma)\in[0,1]^N$ indexed by
$(x,y)\in\cX\times\cY$. Let $K_0\subseteq[0,1]^N$ be the convex hull of
all such error vectors, and let $E=\overline{K_0}\subseteq[0,1]^N$ be its
closure, which is compact and convex. Consider the closed convex orthant
$U=(-\infty,21/64]^N$.

Suppose for contradiction that $E\cap U=\emptyset$. Since $E$ is compact
and $U$ is closed and convex, there exist $x^*\in E$ and $y^*\in U$
minimizing the Euclidean distance $\|x-y\|_2$. Let $v=x^*-y^*\ne 0$. By
standard separating-hyperplane geometry, $\braket{v}{x-x^*}\ge 0$ for
all $x\in E$ and $\braket{v}{y-y^*}\le 0$ for all $y\in U$. Because $U$
is unbounded below in every coordinate, every entry of $v$ must be
nonnegative; normalizing $\mu=v/\|v\|_1$ yields a probability
distribution on $\cX\times\cY$. Taking $y=(21/64)\mathbf{1}\in U$ in the
supporting inequality, and using $y^*\in U$, gives
$\braket{\mu}{y^*}=21/64$, so
\[
  \braket{\mu}{x}\ \ge\ \braket{\mu}{x^*}
  \ =\ \braket{\mu}{y^*}+\frac{\|v\|_2^2}{\|v\|_1}
  \ >\ \frac{21}{64}
\]
for every $x\in E$, contradicting the existence of $\Sigma_\mu$.

Hence there exists $x^*\in E\cap U$. Since $E=\overline{K_0}$, we can
choose a point $x'\in K_0$ with
$\|x'-x^*\|_\infty < 1/3-21/64 = 1/192$, so every coordinate of $x'$ is
strictly below $1/3$. By Carath\'eodory's theorem in $\R^N$, $x'$ is a
convex combination $\sum_{j=1}^m p_j e(\Sigma_j)$ of at most $m\le N+1$
genuine finite-entanglement protocols $\Sigma_j$, each obeying the fixed
schedule and communication cap $C_{\max}$. Alice and Bob realize this
finite public mixture using a single finite-dimensional shared pure state
$\sum_{j=1}^m\sqrt{p_j}\ket{j,j}\otimes\ket{\chi_j}$ (embedded into a
common direct sum of the finite-dimensional auxiliary spaces), measuring
their shared copy of $j$ in the computational basis at the start and
executing $\Sigma_j$. The resulting protocol uses finite entanglement,
at most $C_{\max}$ qubits, and has error $<1/3$ on every input.
\end{proof}

\section{Analytic modular flows and proof of Theorem~\ref{thm:main-modular} and Corollary~\ref{cor:qsr}}\label{sec:modular}

We now prove Theorem~\ref{thm:main-modular} and Corollary~\ref{cor:qsr}
directly, independently of the packet network in later sections.

\subsection{Lattice-rounded modular flows and strip contractivity}\label{sec:strip}

Fix a prior $\mu$ (or a single known input purification $\ket{\xi}$ in
Corollary~\ref{cor:qsr}), and let $\ket{\xi}$ and $\ket{\eta}$ be the
normalized initial and final global states of the protocol $\Pi$,
including the reference $R$. In this section we write $A,B$ for the
sender and receiver workspaces at a transfer, excluding the travelling
register $C$. Set $\gamma=1/(100r)$.

At each transfer $t\in\{1,\dots,r\}$ and each side $S\in\{A,B\}$, we
construct positive definite approximations $D_{SC},D_S$ whose eigenvalues
all belong to the multiplicative lattice $2^{\gamma\Z}$ and satisfy
\begin{equation}\label{eq:lat-order}
  \Tr_C(D_{SC})\ \preceq\ D_S.
\end{equation}
Explicitly, let $d_C=\dim(\cH_C)$ and pick $\epsilon>0$. Form
$\rho_{SC}^{(\epsilon)}=\rho_{SC}+\epsilon I_{SC}$ and
$\rho_S^{(\epsilon)}=\rho_S+\epsilon d_C I_S$, which satisfy
$\Tr_C(\rho_{SC}^{(\epsilon)})=\rho_S^{(\epsilon)}$. In their
respective eigenbases, round each eigenvalue of $\rho_{SC}^{(\epsilon)}$
\emph{down} to the largest element of $2^{\gamma\Z}$ not exceeding it to
obtain $D_{SC}$, and round each eigenvalue of $\rho_S^{(\epsilon)}$
\emph{up} to the smallest element of $2^{\gamma\Z}$ not less than it to
obtain $D_S$. Because rounding down decreases $D_{SC}$ in the Loewner
order and rounding up increases $D_S$, condition~\eqref{eq:lat-order}
holds identically.

At cut $t$, define the analytic operator family on $ABC$ (with $C$
overlapping both sides) by
\begin{equation}\label{eq:G-def}
  G_t(z)\ =\ D_{BC}^{-z}\,D_B^z\,D_A^z\,D_{AC}^{-z},
  \qquad z\in\C,
\end{equation}
where $D_A^z$ and $D_B^z$ act tensored with the identity on the
remaining registers. The factors may fail to commute.

\begin{lemma}[Strip contractivity and cut-derivative nonnegativity]\label{lem:strip-contractive}
Parts~(1) and~(2) hold for every cut $t$ and every positive definite pair
$D_{SC},D_S$ satisfying~\eqref{eq:lat-order}; part~(3) concerns the
rounded pairs constructed above:
\begin{enumerate}
  \item $G_t(z)$ is unitary on the imaginary axis $\Re z=0$ and satisfies
        $\|G_t(z)\|_\op\le 1$ throughout the strip $-1/2\le\Re z\le 0$.
  \item Writing
        \[
          b_{t,S}\ =\ \Tr(\rho_S\ln D_S)-\Tr(\rho_{SC}\ln D_{SC})
          \qquad (S\in\{A,B\}),
        \]
        the cut sum $b_t=b_{t,A}+b_{t,B}$ is real and nonnegative,
        $b_t\ge 0$ (even though an individual one-sided term $b_{t,S}$
        may be negative).
  \item For sufficiently small $\epsilon>0$, the rounded operators
        satisfy $\sum_{t=1}^r b_t \le (\ln 2)I_\mu + 1/2 < I_\mu + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) When $\Re z=0$, all four factors in~\eqref{eq:G-def} are unitary, so
$G_t(z)$ is unitary. Now fix $z=-1/2+iy$ ($y\in\R$) on the left boundary,
and define the local operators
\[
  K_A\ =\ D_A^z D_{AC}^{-z}\quad\text{on }AC,
  \qquad
  K_B\ =\ D_B^{\bar z} D_{BC}^{-\bar z}\quad\text{on }BC.
\]
Taking the adjoint reverses the order and conjugates the exponent, giving
$K_B^\dagger=D_{BC}^{-z}D_B^z$ and hence $G_t(z)=K_B^\dagger K_A$. Using
$z+\bar z=-1$ and~\eqref{eq:lat-order},
\[
  \Tr_C(K_A K_A^\dagger)
  \ =\ D_A^z\,\Tr_C(D_{AC}^{-z-\bar z})\,D_A^{\bar z}
  \ =\ D_A^z\,\Tr_C(D_{AC})\,D_A^{\bar z}
  \ \preceq\ D_A^{z+1+\bar z}
  \ =\ I_A,
\]
and identically $\Tr_C(K_B K_B^\dagger)\preceq I_B$. Fix an orthonormal
basis $\{\ket{c}\}$ of $\cH_C$ and set
$A_c=(I_A\otimes\bra{c})K_A\colon\cH_{AC}\to\cH_A$ and
$B_c=(I_B\otimes\bra{c})K_B\colon\cH_{BC}\to\cH_B$. In the ownership
identification from $(AC)B$ to $A(BC)$, the matrix elements of
$K_B^\dagger K_A$ agree with the sum $\sum_c A_c\otimes B_c^\dagger$,
which factors as the product of a block row with entries
$A_c\otimes I_{BC}$ and a block column with entries $I_{AC}\otimes B_c^\dagger$.
The squared operator norm of the block row is
$\|\sum_c A_c A_c^\dagger\|_\op=\|\Tr_C(K_A K_A^\dagger)\|_\op\le 1$, and
the squared operator norm of the block column is
$\|\sum_c B_c B_c^\dagger\|_\op=\|\Tr_C(K_B K_B^\dagger)\|_\op\le 1$.
Hence $\|G_t(-1/2+iy)\|_\op\le 1$ for all $y\in\R$.

Since $D_{AC},D_A,D_{BC},D_B$ are fixed finite-dimensional positive
definite matrices, $\|G_t(z)\|_\op$ is uniformly bounded on the closed
strip $-1/2\le\Re z\le 0$. For any unit vectors $u,v$ and any
$\epsilon'>0$, the holomorphic function
$h_{\epsilon'}(z)=e^{\epsilon' z^2}\braket{u}{G_t(z)v}$ obeys
$|h_{\epsilon'}(z)|\le e^{\epsilon'/4}$ on both vertical lines
$\Re z\in\{-1/2,0\}$ and $|h_{\epsilon'}(z)|\le C e^{\epsilon'(1/4-Y^2)}$
on horizontal segments $\Im z=\pm Y$. Applying the maximum modulus
principle on $[-1/2,0]\times[-Y,Y]$, letting $Y\to\infty$, and then
letting $\epsilon'\downarrow 0$ gives $|\braket{u}{G_t(z)v}|\le 1$
throughout the strip.

(2) Let $\ket{\psi_t}$ be the normalized global state at cut $t$ and put
$f_t(z)=\bra{\psi_t}G_t(z)\ket{\psi_t}$. Because $G_t(0)=I$, product-rule
differentiation at $z=0$ involves no commutativity assumptions and gives
\[
  f_t'(0)
  \ =\ \bra{\psi_t}(-\ln D_{BC}+\ln D_B+\ln D_A-\ln D_{AC})\ket{\psi_t}
  \ =\ b_{t,A}+b_{t,B}\ =\ b_t.
\]
Each trace is the expectation of a Hermitian matrix on a positive state,
so $b_t\in\R$. By part~(1), $\Re f_t(-h)\le |f_t(-h)|\le 1=f_t(0)$ for
all $h\in(0,1/2]$, whence
\[
  b_t\ =\ \Re f_t'(0)\ =\ \lim_{h\downarrow 0}\frac{1-\Re f_t(-h)}{h}\ \ge\ 0.
\]
This proof of $b_t\ge 0$ uses only~\eqref{eq:lat-order} and strip
contractivity.

(3) Without rounding, $\Tr(\rho_S\ln\rho_S^{(\epsilon)})-
\Tr(\rho_{SC}\ln\rho_{SC}^{(\epsilon)})$ converges as $\epsilon\downarrow 0$
to $(\ln 2)H(C\mid S)$ because zero eigenvalues of $\rho_{SC}$ and
$\rho_S$ carry zero expectation weight. Rounding $D_{SC}$ down and $D_S$
up increases each side's contribution by at most $2\gamma\ln 2$, hence at
most $4r\gamma\ln 2 = (4/100)\ln 2 < 1/3$ across all $r$ cuts. Choosing
$\epsilon>0$ sufficiently small yields
$\sum_{t=1}^r b_t \le (\ln 2)I_\mu + 1/2 < I_\mu + 1$.
\end{proof}

\subsection{Single-function Poisson boundary estimate}\label{sec:poisson}

For any vector of nonnegative rates $\lambda=(\lambda_1,\dots,\lambda_r)\in[0,2]^r$,
insert the operator $G_t(\lambda_t z)$ at each transfer $t$ while keeping
all local isometries $L_0,\dots,L_r$ of $\Pi$ intact, and define the
scalar entire function
\begin{equation}\label{eq:F-def}
  F_\lambda(z)\ =\ \bra{\eta}\,L_r G_r(\lambda_r z)L_{r-1}\cdots L_1 G_1(\lambda_1 z)L_0\,\ket{\xi}.
\end{equation}
Because $\lambda_t\in[0,2]$, we have $-1/2\le\Re(\lambda_t z)\le 0$
whenever $-1/4\le\Re z\le 0$. By Lemma~\ref{lem:strip-contractive}(1),
$|F_\lambda(z)|\le 1$ on the strip $-1/4\le\Re z\le 0$, and
$F_\lambda(0)=\braket{\eta}{\eta}=1$. Differentiating one factor at a
time at $z=0$, all later isometries cancel against $\bra{\eta}$ via
$L_k^\dagger L_k=I$, leaving the cut expectations of $G_t'(0)$:
\begin{equation}\label{eq:F-deriv}
  F_\lambda'(0)\ =\ \sum_{t=1}^r \lambda_t b_t
  \ \in\ \big[0,\,2(I_\mu+1)\big].
\end{equation}
The sign restrictions keep each argument in the strip and bound the
derivative by twice the total cut sum.

\begin{lemma}[Poisson average on the imaginary axis]\label{lem:poisson}
Set $a=1/4$. For any $T\in(0,a/(2\pi)]$ and any $\lambda\in[0,2]^r$,
\begin{equation}\label{eq:poisson-bound}
  \frac{1}{T}\int_T^{2T}\big(1-\Re F_\lambda(it)\big)\,dt
  \ \le\ 16\pi T(I_\mu+1).
\end{equation}
\end{lemma}

\begin{proof}
Put $u(z)=1-\Re F_\lambda(z)$, which is harmonic and satisfies
$0\le u(z)\le 2$ on the strip $-a\le\Re z\le 0$, with $u(0)=0$.
The conformal map $w=\exp(-i\pi z/a)$ sends the open strip
$-a<\Re z<0$ onto the upper half-plane $\Im w>0$, sending $z=-h$
($0<h<a$) to $w_0=e^{i\pi h/a}$ and sending the right boundary $z=it$
($t\in\R$) to the positive real half-line $x=e^{\pi t/a}$ with
$dx=(\pi/a)x\,dt$. The M\"obius map $\zeta=(w-w_0)/(w-\overline{w_0})$
sends the upper half-plane to the open unit disk with $\zeta(w_0)=0$.
Applying the Poisson integral formula on circles of radius $r'\uparrow 1$
and passing to the limit by boundedness ($0\le u\le 2$; the two
endpoints $0,\infty$ have measure zero) gives the upper half-plane
Poisson kernel $\Im(w_0)/(\pi|x-w_0|^2)$ on the real axis. Dropping the
nonnegative contribution from the negative real axis (corresponding to
$\Re z=-a$) yields
\[
  u(-h)
  \ \ge\ \int_0^\infty u\!\left(i\frac{a}{\pi}\ln x\right)
         \frac{\sin(\pi h/a)}{\pi|x-e^{i\pi h/a}|^2}\,dx
  \ =\ \int_{-\infty}^\infty u(it)
       \frac{\sin(\pi h/a)}{2a\big(\cosh(\pi t/a)-\cos(\pi h/a)\big)}\,dt,
\]
since $|x-e^{i\pi h/a}|^2=2x(\cosh(\pi t/a)-\cos(\pi h/a))$. Dividing
both sides by $h>0$, restricting the nonnegative integrand to $[T,2T]$,
and letting $h\downarrow 0$ via Fatou's lemma gives
\[
  \int_T^{2T} u(it)\frac{\pi}{2a^2\big(\cosh(\pi t/a)-1\big)}\,dt
  \ \le\ \lim_{h\downarrow 0}\frac{u(-h)}{h}
  \ =\ \Re F_\lambda'(0)
  \ \le\ 2(I_\mu+1).
\]
For $0<v\le 1$, $\cosh v - 1 \le v^2$ (since $\sum_{k\ge 1}v^{2k}/(2k)!
\le v^2\sum_{k\ge 1}1/(2k)! < v^2$). Because $0<T\le a/(2\pi)$, every
$t\in[T,2T]$ satisfies $v=\pi t/a\in(0,1]$, so
\[
  \frac{\pi}{2a^2(\cosh(\pi t/a)-1)}
  \ \ge\ \frac{1}{2\pi t^2}
  \ \ge\ \frac{1}{8\pi T^2}.
\]
Dividing by $T/(8\pi T^2)=1/(8\pi T)$ yields~\eqref{eq:poisson-bound}.
\end{proof}

\subsection{Smooth spectral window and weighted output bounds}\label{sec:window}

Fix $T=2^{-16}/(1+I_\mu)$ (note $T\le 2^{-16}<1/(8\pi)=a/(2\pi)$) and
let $m=\ceil{20\log(2+r)}$. Draw independent random rates
$\lambda_1,\dots,\lambda_r\in[0,2]$ each from the smooth probability
density proportional to $\cos^{2m}(\pi(\lambda-1)/2)$ on $[0,2]$.
Averaging~\eqref{eq:poisson-bound} over $\lambda$ and applying Fubini's
theorem, there exists a single deterministic time $\tau\in[T,2T]$ such that
\begin{equation}\label{eq:chosen-t}
  1 - \Re\,\E_\lambda F_\lambda(i\tau)\ \le\ 16\pi T(1+I_\mu)\ =\ 16\pi\cdot 2^{-16}.
\end{equation}
Fix this common $\tau$ for all $r$ transfers. By independence of
$\lambda_1,\dots,\lambda_r$, the expectation $\E_\lambda F_\lambda(i\tau)$
is obtained by inserting the single-cut mean operator
$W_t^{\mathrm{ideal}}=\E_{\lambda_t} G_t(i\lambda_t\tau)$ at every transfer $t$.

Drop the cut subscript $t$ for the rest of this subsection and set
$b=\gamma(\ln 2)\tau$. Observe that $2b\le 4\gamma(\ln 2)T<\pi$, so the
interval $[0,2b]$ lies strictly inside $[-\pi,\pi]$. Under the change of
variable $\theta=\gamma(\ln 2)\tau\lambda=b\lambda$, the square root of the
rate density on the circle $[-\pi,\pi]$ (with normalized measure
$d\theta/(2\pi)$) is the $L^2$-normalized function
\[
  g(\theta)\ =\ c_{m,b}\cos^m\!\big(\pi(\theta/b-1)/2\big)\,1_{[0,2b]}(\theta)
             \ =\ c_{m,b}\sin^m\!\big(\pi\theta/(2b)\big)\,1_{[0,2b]}(\theta).
\]
At both endpoints $\theta=0$ and $\theta=2b$, $g$ vanishes to order $m$;
extending by zero on $[-\pi,\pi]\setminus[0,2b]$ produces a periodic
$C^{m-1}$ function whose weak $m$-th derivative $g^{(m)}$ is piecewise
continuous with no endpoint atoms. On $[0,2b]$, expanding
$\sin^m(\pi\theta/(2b))$ via Euler's formula gives a linear combination
of exponentials $\exp(i(m-2j)\pi\theta/(2b))$ ($0\le j\le m$) whose
angular frequencies differ by integer multiples of $\pi/b$ and are
therefore mutually orthogonal on $[0,2b]$ (of length $2b$). Since the
largest frequency has magnitude $\pi m/(2b)$ and $\|g\|_2=1$,
Parseval on $[0,2b]$ gives
\[
  \|g^{(m)}\|_{L^2([-\pi,\pi])}\ \le\ \left(\frac{\pi m}{2b}\right)^m.
\]
Put $D=\ceil{4\pi m/b}$, so $\pi m/(2bD)\le 1/8$. Integrating by parts
$m$ times on the circle (with zero boundary terms because $g\in C^{m-1}$)
gives $\widehat{g^{(m)}}_j=(ij)^m\widehat g_j$, and Bessel's inequality
for $g^{(m)}$ yields
\[
  \sum_{|j|>D}|\widehat g_j|^2
  \ \le\ D^{-2m}\sum_{j\in\Z}|\widehat{g^{(m)}}_j|^2
  \ \le\ \left(\frac{\pi m}{2bD}\right)^{2m}
  \ \le\ 8^{-2m}.
\]
Truncate the Fourier series of $g$ to $[-D,D]$ and renormalize in $L^2$
to obtain the trigonometric polynomial
$w(\theta)=\sum_{|j|\le D} w_j e^{ij\theta}$ with $\sum_{|j|\le D}|w_j|^2=1$.
Writing $g_D$ for the unnormalized truncation, $\|g-g_D\|_2\le 8^{-m}$
and hence $\|g-w\|_2\le 2\cdot 8^{-m}$, so Cauchy--Schwarz gives
\[
  \int_{-\pi}^\pi\big|\,|g(\theta)|^2-|w(\theta)|^2\,\big|\,\frac{d\theta}{2\pi}
  \ \le\ \|g-w\|_2\|g+w\|_2
  \ \le\ 4\cdot 8^{-m}.
\]
Consequently, replacing the exact density $|g|^2$ by the band-limited
density $|w|^2$ alters each cut's expected operator by at most
$4\cdot 8^{-m}$ in operator norm.

Now expand the modular factors on the lattice $2^{\gamma\Z}$. Let $E_j$
and $\mathsf{L}_i$ be the spectral projections of $D_A$ and $D_{AC}$ at
eigenvalues $2^{\gamma j}$ and $2^{\gamma i}$, respectively, and let
$F_j$ and $M_i$ be the corresponding spectral projections of $D_B$ and
$D_{BC}$. Define the finite Laurent polynomials
\[
  P(\theta)\ =\ D_A^{i\theta/(\gamma\ln 2)}D_{AC}^{-i\theta/(\gamma\ln 2)}
             \ =\ \sum_s P_s e^{is\theta},
  \qquad
  Q(\theta)\ =\ D_B^{-i\theta/(\gamma\ln 2)}D_{BC}^{i\theta/(\gamma\ln 2)}
             \ =\ \sum_s Q_s e^{is\theta},
\]
where $P_s=\sum_{j-i=s} E_j \mathsf{L}_i$ and $Q_s=\sum_{i-j=s} F_j M_i$. Notice
that $Q(\theta)$ carries the reversed sign so that
$Q(\theta)^\dagger P(\theta)=G(i\theta/(\gamma\ln 2))$. Convolve with the
window coefficients:
\[
  U_n\ =\ \sum_s w_{n-s}P_s,
  \qquad
  V_n\ =\ \sum_s w_{n-s}Q_s,
  \qquad n\in\Z.
\]
Only finitely many $U_n,V_n$ are nonzero.

\begin{lemma}[Laurent identities and weighted output bounds]\label{lem:laurent-weighted}
Set $k_n=\floor{\gamma n}$ and $H=2^{1+\gamma D}(2D+1)$. Then
\begin{equation}\label{eq:laurent-id}
  \sum_{n\in\Z} U_n^\dagger U_n\ =\ I_{AC},
  \qquad
  \sum_{n\in\Z} V_n^\dagger V_n\ =\ I_{BC},
  \qquad
  W\ :=\ \sum_{n\in\Z} V_n^\dagger U_n
       \ =\ \int_{-\pi}^\pi |w(\theta)|^2 Q(\theta)^\dagger P(\theta)\,\frac{d\theta}{2\pi},
\end{equation}
and the weighted partial-trace output sums obey
\begin{equation}\label{eq:weighted-out}
  \sum_{n\in\Z} 2^{-k_n}\Tr_C(U_n U_n^\dagger)\ \preceq\ H\,I_A,
  \qquad
  \sum_{n\in\Z} 2^{k_n}\Tr_C(V_n V_n^\dagger)\ \preceq\ H\,I_B,
\end{equation}
with $\log H = O((1+I_\mu)\log(2+r))$.
\end{lemma}

\begin{proof}
Expanding $\sum_n V_n^\dagger U_n=\sum_{s,s'} Q_{s'}^\dagger P_s
\sum_n \overline{w_{n-s'}}w_{n-s}$, the inner sum is the constant term of
$|w(\theta)|^2 e^{i(s-s')\theta}$, which equals the integral on the right
of~\eqref{eq:laurent-id}. The same Parseval calculation with $P^\dagger P=I$
and $Q^\dagger Q=I$ on the unit circle gives the first two identities
of~\eqref{eq:laurent-id}.

For~\eqref{eq:weighted-out}, fix $s\in\Z$. In
$P_s P_s^\dagger=\sum_{j-i=s}\sum_{j'-i'=s} E_j \mathsf{L}_i \mathsf{L}_{i'} E_{j'}$,
orthogonality $\mathsf{L}_i \mathsf{L}_{i'}=\delta_{ii'}\mathsf{L}_i$ forces $i=i'$ and hence
$j=j'$, so $P_s P_s^\dagger=\sum_j E_j \mathsf{L}_{j-s} E_j$. Multiplying by
$2^{-\gamma s}=2^{\gamma(j-s)}2^{-\gamma j}$ and summing over $s$ yields
\[
  \sum_s 2^{-\gamma s}\Tr_C(P_s P_s^\dagger)
  \ =\ \sum_j 2^{-\gamma j} E_j\Big(\Tr_C\sum_i 2^{\gamma i}\mathsf{L}_i\Big)E_j
  \ =\ \sum_j 2^{-\gamma j} E_j(\Tr_C D_{AC})E_j
  \ \preceq\ \sum_j E_j\ =\ I_A
\]
by~\eqref{eq:lat-order}. By vector Cauchy--Schwarz on $U_n^\dagger z$ and
$\sum_{|j|\le D}|w_j|^2=1$,
\[
  U_n U_n^\dagger
  \ =\ \Big(\sum_{|s-n|\le D} w_{n-s}P_s\Big)\Big(\sum_{|s'-n|\le D} \overline{w_{n-s'}}P_{s'}^\dagger\Big)
  \ \preceq\ \sum_{|s-n|\le D} P_s P_s^\dagger.
\]
Whenever $|s-n|\le D$, we have $k_n=\floor{\gamma n}>\gamma n-1\ge
\gamma s-\gamma D-1$, hence $2^{-k_n}\le 2^{1+\gamma D}2^{-\gamma s}$.
Each $s$ appears for at most $2D+1$ values of $n$, giving the first
inequality in~\eqref{eq:weighted-out}. On the receiver side, $Q_s$ has
reversed frequency $s=i-j$, so
$\sum_s 2^{\gamma s}\Tr_C(Q_s Q_s^\dagger)=\sum_j 2^{-\gamma j}F_j(\Tr_C D_{BC})F_j\preceq I_B$,
and $k_n\le\gamma n\le\gamma s+\gamma D$ yields
$2^{k_n}\le 2^{\gamma D}2^{\gamma s}$, proving the second inequality
of~\eqref{eq:weighted-out} with the same $H=2^{1+\gamma D}(2D+1)$.

Finally, since $\tau\ge T=2^{-16}/(1+I_\mu)$ and $b=\gamma(\ln 2)\tau$, we have
\[
  \gamma D\ \le\ \gamma + \frac{4\pi m}{(\ln 2)T}\ =\ O\big((1+I_\mu)\log(2+r)\big),
  \qquad
  D\ =\ O\big(r(1+I_\mu)\log(2+r)\big),
\]
so $\log H = 1+\gamma D+\log(2D+1)=O((1+I_\mu)\log(2+r))$.
\end{proof}

\subsection{Uncommunicated shifts of a finite entangled catalyst}\label{sec:catalyst}

The weighted bounds~\eqref{eq:weighted-out} contain opposing factors
$2^{-k_n}$ and $2^{k_n}$ corresponding to positive and negative shifts in
conditional entropy. To absorb both signs locally without communicating
the frequency index $n$, we supply at each cut a fresh finite-dimensional
entangled catalyst state on two auxiliary registers:
\begin{equation}\label{eq:chi-def}
  \ket{\chi}\ =\ \frac{1}{\sqrt{M}}\sum_{i=0}^{M-1}\ket{\Phi_i},
  \qquad
  \ket{\Phi_i}\ =\ 2^{-i/2}\sum_{l=0}^{2^i-1}\ket{i,l}\otimes\ket{i,l},
\end{equation}
where $M$ is a sufficiently large finite integer chosen below. Notice
that the two halves of $\ket{\chi}$ carry matching computational-basis
labels $(i,l)$.

Define the \emph{union} support of the two operator families in~\eqref{eq:laurent-id}:
\begin{equation}\label{eq:union-K}
  \cN\ =\ \{n\in\Z : U_n\ne 0\text{ or }V_n\ne 0\},
  \qquad
  K\ =\ \max_{n\in\cN}|k_n|,
\end{equation}
and require $M>2K$. The union bounds every shift entering either local
input sum. For example, put $a=1/\gamma=100r$ and take scalar Laurent
factors $P=e^{ia\theta}$ and $Q=e^{-ia\theta}$ with window coefficients
$(w_{-a},w_0,w_a)=(1/3,2/3,2i/3)$. The respective supports are
$\{0,a,2a\}$ and $\{-2a,-a,0\}$. Their intersection would give $K=0$,
although the extreme shifts are $2$ and $-2$. With $M=3$, the input sums
at level $i=1$ below are $5/9$ and $8/9$; the correct $K=2$ and $M=5$
give both sums equal to $1$ at $i=2$. This example concerns the Laurent
and shift identities alone.

For integers $q\ge 0$ and a $q$-bit word $l\in\{0,\dots,2^q-1\}$ (with a
single empty word when $q=0$), define the partial isometry $J_{q,l}$ on
the auxiliary register that maps $\ket{i,h}\mapsto\ket{i+q,\,2^q h+l}$
whenever $0\le i<M-q$, and annihilates levels $i\ge M-q$. Let $P_{<M-q}$
and $P_{\ge q}$ denote the projections onto levels $0\le i<M-q$ and
$q\le i<M$, respectively. Then
\begin{equation}\label{eq:J-ident}
  J_{q,l}^\dagger J_{q,l'}\ =\ \delta_{ll'}P_{<M-q},
  \qquad
  \sum_{l=0}^{2^q-1} J_{q,l}J_{q,l}^\dagger\ =\ P_{\ge q}.
\end{equation}
For each $n\in\cN$, each word $l\in\{0,\dots,2^{|k_n|}-1\}$, and each
computational-basis state $\ket{c}$ of $C$, put $q=|k_n|$ and define
matching local operators indexed by $\alpha=(n,l,c)$:
\begin{align*}
  k_n\ge 0:\qquad
  A_\alpha&\ =\ (\bra{c}_C U_n)\otimes 2^{-q/2}J_{q,l},
  & B_\alpha&\ =\ (\bra{c}_C V_n)\otimes J_{q,l}^\dagger,\\
  k_n<0:\qquad
  A_\alpha&\ =\ (\bra{c}_C U_n)\otimes J_{q,l}^\dagger,
  & B_\alpha&\ =\ (\bra{c}_C V_n)\otimes 2^{-q/2}J_{q,l}.
\end{align*}
Here $A_\alpha$ maps $A C\,\mathrm{aux}_A\to A\,\mathrm{aux}_A$ and
$B_\alpha$ maps $B C\,\mathrm{aux}_B\to B\,\mathrm{aux}_B$.

\begin{lemma}[Catalyst operator bounds and contraction]\label{lem:catalyst}
Let $D_X=\sum_\alpha A_\alpha^\dagger A_\alpha$ and
$D_Y=\sum_\alpha B_\alpha^\dagger B_\alpha$. Then
\begin{equation}\label{eq:AB-bounds}
  D_X\ \preceq\ I,\qquad
  \sum_\alpha A_\alpha A_\alpha^\dagger\ \preceq\ H\,I,\qquad
  D_Y\ \preceq\ I,\qquad
  \sum_\alpha B_\alpha B_\alpha^\dagger\ \preceq\ H\,I.
\end{equation}
Furthermore, both $I-D_X$ and $I-D_Y$ vanish identically on all interior
auxiliary levels $K\le i<M-K$, and contracting the auxiliary registers
against $\ket{\chi}$ at both ends produces
\begin{equation}\label{eq:chi-contract}
  \bra{\chi}\sum_\alpha A_\alpha\otimes B_\alpha^\dagger\ket{\chi}
  \ =\ \sum_{n\in\cN}\left(1-\frac{|k_n|}{M}\right)V_n^\dagger U_n,
\end{equation}
which differs from $W$ in~\eqref{eq:laurent-id} by at most $K/M$ in
operator norm.
\end{lemma}

\begin{proof}
Summing over $c$ gives $\sum_c U_n^\dagger\ket{c}\bra{c}U_n=U_n^\dagger U_n$
and $\sum_c\bra{c}U_n U_n^\dagger\ket{c}=\Tr_C(U_n U_n^\dagger)$, and
analogously for $V_n$. Summing over $l\in\{0,\dots,2^q-1\}$ using
\eqref{eq:J-ident} yields the auxiliary factors:
for $k_n\ge 0$, $A^\dagger A$ carries $2^{-q}\sum_l P_{<M-q}=P_{<M-q}$,
$A A^\dagger$ carries $2^{-q}P_{\ge q}$, $B^\dagger B$ carries $P_{\ge q}$,
and $B B^\dagger$ carries $\sum_l P_{<M-q}=2^q P_{<M-q}$; for $k_n<0$, the
roles swap, so $A^\dagger A$ carries $P_{\ge q}$, $A A^\dagger$ carries
$2^q P_{<M-q}$, $B^\dagger B$ carries $P_{<M-q}$, and $B B^\dagger$ carries
$2^{-q}P_{\ge q}$. In both cases, every $n\in\cN$ has $q=|k_n|\le K$, so
$P_{<M-q}$ and $P_{\ge q}$ are projections $\preceq I$ that act as the
identity on all levels $K\le i<M-K$. Summing over $n\in\cN$ via
\eqref{eq:laurent-id} proves $D_X,D_Y\preceq I$ with exact equality on
$K\le i<M-K$, while~\eqref{eq:weighted-out} yields both output bounds in
\eqref{eq:AB-bounds}.

For~\eqref{eq:chi-contract}, when $k_n=q\ge 0$ and $0\le i<M-q$, the
normalized sum of paired real shifts $2^{-q/2}\sum_l J_{q,l}\otimes J_{q,l}$
maps the normalized level state $\ket{\Phi_i}$ exactly onto
$\ket{\Phi_{i+q}}$, and annihilates $i\ge M-q$. Hence
\[
  \bra{\chi}\Big(2^{-q/2}\sum_{l=0}^{2^q-1}J_{q,l}\otimes J_{q,l}\Big)\ket{\chi}
  \ =\ \frac{1}{M}\sum_{i=0}^{M-q-1}\braket{\Phi_{i+q}}{\Phi_{i+q}}
  \ =\ 1-\frac{q}{M}.
\]
When $k_n=-q<0$, the auxiliary operator is the adjoint of the positive
shift, which maps $\ket{\Phi_i}\mapsto\ket{\Phi_{i-q}}$ for $q\le i<M$
and gives the identical overlap $1-q/M$. Summing over $c$ reconnects
$U_n$ and $V_n^\dagger$ across $C$, establishing~\eqref{eq:chi-contract}.
Finally, writing $\mathcal{U}$ and $\mathcal{V}$ for the isometry columns
with blocks $U_n$ and $V_n$ (using~\eqref{eq:laurent-id}), the difference
$W-\bra{\chi}\sum_\alpha A_\alpha\otimes B_\alpha^\dagger\ket{\chi}$
equals $\mathcal{V}^\dagger\operatorname{diag}(|k_n|/M)\mathcal{U}$,
whose operator norm is at most $\max_{n\in\cN}(|k_n|/M)=K/M$.
\end{proof}

\subsection{Fourth-root random phase code, clipping, and completion of proofs}\label{sec:phase-code}

Choose a power of two $d$ and draw independent uniform fourth roots of
unity $\omega_{j\alpha}\in\{1,i,-1,-i\}$ for $j\in\{0,\dots,d-1\}$ and
all $\alpha=(n,l,c)$, shared publicly between sender and receiver (at
fixed prior we will derandomize to a single deterministic code). Define
two maps into a $d$-dimensional message code register:
\[
  X\ =\ d^{-1/2}\sum_{j=0}^{d-1}\sum_\alpha \ket{j}\otimes\omega_{j\alpha}A_\alpha,
  \qquad
  Y\ =\ d^{-1/2}\sum_{j=0}^{d-1}\sum_\alpha \ket{j}\otimes\omega_{j\alpha}B_\alpha.
\]

\begin{lemma}[Fourth-root variance and noncommuting singular-value clipping]\label{lem:clip}
The random maps $X,Y$ satisfy $\E(X^\dagger X)=D_X$,
$\E(Y^\dagger Y)=D_Y$, and
\begin{equation}\label{eq:fourth-var}
  \E\big[(X^\dagger X - D_X)^2\big]
  \ =\ \frac{1}{d}\sum_{\alpha\ne\beta}A_\alpha^\dagger A_\beta A_\beta^\dagger A_\alpha
  \ \preceq\ \frac{H}{d}\,I,
\end{equation}
and identically $\E[(Y^\dagger Y-D_Y)^2]\preceq (H/d)I$. Let $X'$ and $Y'$
be obtained from $X$ and $Y$ by clipping every singular value larger than
$1$ down to $1$ (keeping singular vectors fixed). Then for every unit
vector $z$ on the ordinary system and arbitrary spectators,
\begin{equation}\label{eq:clip-rms}
  \big(\E\|(X-X')(z\otimes\ket{\chi})\|^2\big)^{1/2}
  \ \le\ \sqrt{\frac{H}{d}}+\sqrt{\frac{2K}{M}},
\end{equation}
with the same estimate for $Y-Y'$. Moreover, letting
$\overline{T}=\E\big[\bra{\chi}(Y'^\dagger X')\ket{\chi}\big]$ be the
expected contracted transfer projected onto $\ket{\chi}$ at both ends,
\begin{equation}\label{eq:one-cut-err}
  \|\overline{T}-W\|_\op
  \ \le\ \frac{K}{M}+2\sqrt{\frac{H}{d}}+2\sqrt{\frac{2K}{M}}.
\end{equation}
\end{lemma}

\begin{proof}
Write $X^\dagger X-D_X=d^{-1}\sum_{j}\sum_{\alpha\ne\beta}
\overline{\omega_{j\alpha}}\omega_{j\beta}A_\alpha^\dagger A_\beta$.
Distinct rows $j\ne j'$ are independent with zero mean, so cross terms
between different rows vanish in expectation. Within a single row $j$,
for $\alpha\ne\beta$ and $\alpha'\ne\beta'$, the fourth-root phase factor
$\overline{\omega_{j\alpha}}\omega_{j\beta}\overline{\omega_{j\alpha'}}\omega_{j\beta'}$
has nonzero expectation if and only if each index has zero net exponent
modulo~$4$. Because $\alpha\ne\beta$ and $\alpha'\ne\beta'$, the square
term $\alpha=\alpha',\beta=\beta'$ has exponent $\pm 2\pmod 4$ and
vanishes (which would survive for real signs);
only the reversed pairing $\alpha=\beta',\beta=\alpha'$ survives, with
expectation $1$. Summing over $j$ and dividing by $d^2$ gives the
equality in~\eqref{eq:fourth-var}, and applying~\eqref{eq:AB-bounds}
yields
\[
  \frac{1}{d}\sum_{\alpha\ne\beta}A_\alpha^\dagger A_\beta A_\beta^\dagger A_\alpha
  \ \preceq\ \frac{1}{d}\sum_\alpha A_\alpha^\dagger\Big(\sum_\beta A_\beta A_\beta^\dagger\Big)A_\alpha
  \ \preceq\ \frac{H}{d}D_X
  \ \preceq\ \frac{H}{d}\,I.
\]

Because $X$ and $X'$ share singular vectors and $(s-1)_+\le |s^2-1|$ for
all $s\ge 0$, functional calculus on the single positive operator
$|X|=(X^\dagger X)^{1/2}$ gives
$(X-X')^\dagger(X-X')=(|X|-I)_+^2\preceq (X^\dagger X-I)^2$.
Setting $v=z\otimes\ket{\chi}$ and applying the triangle inequality in
$L^2(\Omega;\cH)$ to $(X^\dagger X-I)v=(X^\dagger X-D_X)v+(D_X-I)v$
(without assuming that $X^\dagger X$ commutes with $D_X$) gives
\[
  \big(\E\|(X-X')v\|^2\big)^{1/2}
  \ \le\ \big(\E\|(X^\dagger X-D_X)v\|^2\big)^{1/2} + \|(I-D_X)v\|.
\]
The first term is at most $\sqrt{H/d}$ by~\eqref{eq:fourth-var}. For the
second term, Lemma~\ref{lem:catalyst} implies $0\preceq I-D_X\preceq I$
and $(I-D_X)v$ is supported exclusively on the $2K$ boundary levels
$i<K$ and $i\ge M-K$ of $\ket{\chi}$, which carry total squared norm
$2K/M$, establishing~\eqref{eq:clip-rms}. The receiver estimate for $Y'$
is identical.

Finally, for any two unit vectors $u,z$ on the ordinary registers,
writing $v=z\otimes\ket{\chi}$ and $w=u\otimes\ket{\chi}$, the unclipped
expectation satisfies
$\E\braket{Yw}{Xv}=\bra{u}\bra{\chi}\sum_\alpha A_\alpha\otimes B_\alpha^\dagger\ket{\chi}\ket{z}$
because $\E[\overline{\omega_{j\beta}}\omega_{j\alpha}]=\delta_{\alpha\beta}$.
Splitting the clipping difference into
$\braket{(Y-Y')w}{Xv}+\braket{Y'w}{(X-X')v}$, applying Cauchy--Schwarz
over the common phase ensemble,
and using $\E\|Xv\|^2=\braket{v}{D_X v}\le 1$ and $\|Y'w\|\le 1$ gives
\[
  \big|\E\braket{Yw}{Xv}-\E\braket{Y'w}{X'v}\big|
  \ \le\ \big(\E\|(Y-Y')w\|^2\big)^{1/2}+\big(\E\|(X-X')v\|^2\big)^{1/2}
  \ \le\ 2\sqrt{\frac{H}{d}}+2\sqrt{\frac{2K}{M}}.
\]
Combining with Lemma~\ref{lem:catalyst} proves~\eqref{eq:one-cut-err}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-modular} and Corollary~\ref{cor:qsr}]
At each transfer $t\in\{1,\dots,r\}$, choose $M_t\ge 2^{30}r^2(1+K_t)$
and let $d_t$ be the smallest power of two at least $2^{30}r^2 H_t$, so
that~\eqref{eq:one-cut-err} evaluates to
\[
  \|\overline{T}_t - W_t\|_\op
  \ \le\ 2^{-30}r^{-2} + (2+2\sqrt{2})2^{-15}r^{-1}
  \ <\ \frac{1}{1000r}.
\]
Each forward transfer transmits $\log d_t = O((1+I_\mu)\log(2+r))$
qubits. The sender implements the contraction $X_t'$ via an isometric
dilation $X_t'\oplus(I-X_t'^\dagger X_t')^{1/2}$ using a fresh local
failure flag that is never reused; on the failure branch, the sender
transmits a fixed dummy state and never sends a success/failure
notification. The receiver similarly dilates $Y_t'^\dagger$ with a fresh
local failure flag. On failure retain the defect vector in a private
environment, initialize all continuing output registers to fixed states,
and extend subsequent operations by the identity on old flags and
environments; include the blank environments in the target vector below.

Equip the $r$ transfers with fresh independent catalysts
$\ket{\chi_1},\dots,\ket{\chi_r}$ and independent random phase codes. Let
$\ket{\widetilde\eta_{\mathrm{raw}}}$ denote the full random final state
(retaining all catalyst registers and local failure flags), and let
$\ket{\eta_{\mathrm{targ}}}=\ket{\eta}\otimes\bigotimes_{t=1}^r
(\ket{\chi_t}\otimes\ket{0}_{\mathrm{flag},t})$ be the ideal target
vector with every catalyst untouched and every flag equal to success.
(Projecting onto $\ket{\chi_t}$ is solely an analysis step; the physical
protocol never tests the catalysts.) Because catalyst $t$ is touched only
at transfer $t$, in the matrix element
$\braket{\eta_{\mathrm{targ}}}{\widetilde\eta_{\mathrm{raw}}}$ we may
contract $\bra{\chi_t}$ and $\bra{0}_{\mathrm{flag},t}$ immediately after
transfer $t$, reducing the random operator of transfer $t$ to the
contraction $T_t=\bra{\chi_t}(Y_t'^\dagger X_t')\ket{\chi_t}$. Fixing the
codes of transfers $1,\dots,r-1$ and taking conditional expectation over
transfer $r$, induction on $r$ yields exact factorization without
commutativity:
\[
  \E\big[L_r T_r L_{r-1}\cdots L_1 T_1 L_0\big]
  \ =\ L_r \overline{T}_r L_{r-1}\cdots L_1 \overline{T}_1 L_0.
\]
Since $\|\overline{T}_t\|_\op\le 1$, $\|W_t\|_\op\le 1$, and
$\|W_t^{\mathrm{ideal}}\|_\op\le 1$, telescoping across $t=1,\dots,r$
together with~\eqref{eq:chosen-t}, the Fourier error $4\cdot 8^{-m}$ per
cut, and~\eqref{eq:one-cut-err} gives
\begin{align}
  \E\,\Re\braket{\eta_{\mathrm{targ}}}{\widetilde\eta_{\mathrm{raw}}}
  &\ \ge\ \Re\,\E_\lambda F_\lambda(i\tau) - 4r\cdot 8^{-m} - \frac{1}{1000}\nonumber\\
  &\ \ge\ 1 - 16\pi\cdot 2^{-16} - 4r(2+r)^{-60} - \frac{1}{1000}
   \ >\ \frac{99}{100}.\label{eq:overlap-99}
\end{align}
Hence there exists a single deterministic choice of the $r$ phase codes
such that the resulting unit final state $\ket{v}$ satisfies
$\Re\braket{\eta_{\mathrm{targ}}}{v}>99/100$.

\emph{Exact protocols ($\varepsilon_0=0$).}
Bob measures only his original answer register (in the lower bound we
count only all-success branches). Because $\ket{\eta_{\mathrm{targ}}}$ lies entirely
inside the subspace where Bob's answer equals the table value carried by
the input reference $R$ and all flags succeed, Cauchy--Schwarz gives
average success probability at least
$|\braket{\eta_{\mathrm{targ}}}{v}|^2 > (99/100)^2 > 1-21/64$, so the
average error under $\mu$ is strictly below $21/64$.

\emph{Bounded-error protocols ($\varepsilon_0\le 1/100$).}
Here $\ket{\eta_{\mathrm{targ}}}$ has an ideal error component of mass at
most $1/100$, so we do not square the overlap directly. Instead,
\[
  \|\ket{\eta_{\mathrm{targ}}}-\ket{v}\|_2
  \ =\ \sqrt{2-2\Re\braket{\eta_{\mathrm{targ}}}{v}}
  \ <\ \sqrt{\frac{1}{50}}
  \ <\ \frac{1}{7}.
\]
The trace distance between two pure states is at most their Euclidean
vector distance, so for the analytical error-comparison projector
$\sum_{x,y}\ket{x,y}\bra{x,y}_R\otimes\ket{1-f(x,y)}\bra{1-f(x,y)}_{\mathrm{ans}}$
(tensored with the identity on all remaining registers), the probability
changes by at most $1/7$. Thus the average error of the simulating
protocol under $\mu$ is strictly less than $1/100 + 1/7 = 107/700 < 21/64$.

In both cases, padding each forward code register to the uniform
prior-independent cap $C_0\ceil{(1+I)\log(2+r)}$ qubits (keeping the
exact $r$-message schedule of $\Pi$) and applying Lemma~\ref{lem:minimax}
proves Theorem~\ref{thm:main-modular}.

\emph{Proof of Corollary~\ref{cor:qsr}.}
Nothing in Sections~\ref{sec:strip}--\ref{sec:phase-code} up
to~\eqref{eq:overlap-99} uses classical input registers; it applies to
any fixed input purification $\ket{\xi}$. Given $\delta\in(0,1]$,
replace the parameter choices by
\[
  T\ =\ \frac{2^{-16}\delta^2}{1+I_\mu},
  \qquad
  m\ =\ \ceil{20\log(2+r/\delta)},
  \qquad
  M_t\ \ge\ \frac{2^{30}r^2(1+K_t)}{\delta^4},
  \qquad
  d_t\ =\ 2^{\ceil{\log(2^{30}r^2 H_t/\delta^4)}}.
\]
The three error contributions --- analytic Poisson loss, Fourier window
loss, and aggregate coding loss --- are bounded respectively by
\[
  16\pi\cdot 2^{-16}\delta^2,
  \qquad
  4r(2+r/\delta)^{-60}\ \le\ 4\delta^2\cdot 3^{-58},
  \qquad
  2^{-30}\delta^4/r + (2+2\sqrt{2})2^{-15}\delta^2,
\]
each strictly below $\delta^2/1000$ (writing $x=r/\delta\ge 1$ so
$r/\delta^2=x^2/r\le (2+x)^2$). Thus the deterministic code produces a
unit vector $\ket{v}$ satisfying
$\Re\braket{\eta_{\mathrm{targ}}}{v}>1-\delta^2/300$. Tracing out the
auxiliary catalysts, failure flags, and defect environments can only
decrease purified distance (equivalently, increase root fidelity), so the
final state reduced to the protocol registers and untouched reference $R$
lies within purified distance
\[
  \sqrt{1-|\braket{\eta_{\mathrm{targ}}}{v}|^2}
  \ \le\ \sqrt{2(1-\Re\braket{\eta_{\mathrm{targ}}}{v})}
  \ <\ \delta
\]
of the ideal output. Since $\gamma D=O((1+I_\mu)\delta^{-2}\log(2+r/\delta))$
and $\log d_t=O((1+I_\mu)\delta^{-2}\log(2+r/\delta))$, the total
communication over $r$ transfers is
$O(r(1+I_\mu)\delta^{-2}\log(2+r/\delta))$. At $r=1$ and any fixed
$\delta\in(0,1]$, this gives $O_\delta(1+I(C:R\mid B))$.
\end{proof}

\section{Noncommuting spectral reduction and attenuated transfers}\label{sec:spectral}

We now turn to the second compression mechanism, which achieves the
$\sqrt{r}$ bound of Theorem~\ref{thm:spectral-sieve} and the
round-independent memoryless bound of Theorem~\ref{thm:memoryless}.
In contrast to Section~\ref{sec:modular}, here we compress a protocol
using only a positive operator family $\Delta_{S:C}$ on each cut side
$SC$ ($S\in\{A,B'\}$) satisfying
\begin{equation}\label{eq:DS-spec}
  0\ \preceq\ \Delta_{S:C}\ \preceq\ I_{SC},
  \qquad
  \Tr_C(\Delta_{S:C})\ \preceq\ I_S,
  \qquad
  L_S\ :=\ \Tr\big(\rho_{SC}(-\log\Delta_{S:C})\big),
\end{equation}
allowing zero eigenvalues off $\operatorname{supp}(\rho_{SC})$ (with
$-\log 0=+\infty$ by spectral integration on the occupied support).

\begin{lemma}[Noncommuting spectral reduction]\label{lem:spec-red}
For every bipartite state $\rho_{SC}$ there exists a positive operator
$\Delta_{S:C}$ satisfying~\eqref{eq:DS-spec} with $L_S\le 24+6h_{SC}$,
where $h_{SC}$ is defined in~\eqref{eq:h-n-def}. No commutativity between
$\rho_{SC}$ and $\rho_S\otimes I_C$ is assumed.
\end{lemma}

\begin{proof}
Partition $(0,1]$ into dyadic intervals $(2^{-i-1},2^{-i}]$ for integers
$i\ge 0$. Let $P_i$ be the spectral projection of $\rho_{SC}$ onto
$(2^{-i-1},2^{-i}]$, and let $Q_j$ be the spectral projection of $\rho_S$
onto $(2^{-j-1},2^{-j}]$ (acting on $S$ alone, tensored with $I_C$). Note
that $\Tr_C(P_i)\preceq 2^{i+1}\rho_S$ because $2^{-i-1}P_i\preceq\rho_{SC}$,
and $Q_j\rho_S Q_j\preceq 2^{-j}Q_j$. Define the binned probability
distribution $W(i,j)=\Tr(\rho_{SC}P_i Q_j)$ on $\Z_{\ge 0}^2$ (note that
$P_i$ commutes with $\rho_{SC}$ even though $Q_j$ does not). Because
$p\in(2^{-i-1},2^{-i}]$ and $q\in(2^{-j-1},2^{-j}]$ imply
$i-j < 1+\log(q/p)$, we have $\E_W[(i-j)_+]\le 1+h_{SC}$.

For each integer $a\ge 0$, define
\[
  X_a\ =\ \sum_{i\ge 0}\sum_{j\ge i-a} Q_j P_i.
\]
Using $P_i\rho_{SC}P_{i'}=0$ for $i\ne i'$, cyclicity of the trace, and
orthogonality $Q_j Q_{j'}=\delta_{jj'}Q_j$, direct expansion gives
\begin{equation}\label{eq:Xa-err}
  \|(I-X_a)\sqrt{\rho_{SC}}\|_2^2
  \ =\ \sum_{i\ge 0}\sum_{j<i-a}\Tr(\rho_{SC}P_i Q_j)
  \ =\ \Pr_W[i-j>a].
\end{equation}
We next claim $\Tr_C(X_a X_a^\dagger)\preceq 32\cdot 2^a I_S$. For any
vector $z\in\cH_{SC}$, orthogonality of the ranges of $P_i$ and weighted
Cauchy--Schwarz over $s=j+a-i\ge 0$ (using $\sum_{s\ge 0}2^{-s/2}
=(1-2^{-1/2})^{-1}<4$) yield
\[
  \|X_a^\dagger z\|^2
  \ =\ \sum_{i\ge 0}\Big\|\sum_{j\ge i-a}P_i Q_j z\Big\|^2
  \ \le\ 4\sum_{i\ge 0}\sum_{j\ge i-a} 2^{(j+a-i)/2}\|P_i Q_j z\|^2.
\]
Thus $X_a X_a^\dagger\preceq 4\sum_{j\ge 0}\sum_{i\le j+a}2^{(j+a-i)/2}
Q_j P_i Q_j$. Taking $\Tr_C$ and applying $\Tr_C(P_i)\preceq 2^{i+1}\rho_S$
and $Q_j\rho_S Q_j\preceq 2^{-j}Q_j$ gives
\[
  \Tr_C(X_a X_a^\dagger)
  \ \preceq\ 4\sum_{j\ge 0}\sum_{s\ge 0}2^{s/2}\cdot 2^{1+a-s} Q_j
  \ \preceq\ 32\cdot 2^a I_S,
\]
since $\sum_{s\ge 0}2^{-s/2}<4$.

Now define $D_0=2^{-6}\sum_{a\ge 0}2^{-2a}X_a X_a^\dagger$, and obtain
$\Delta_{S:C}$ from $D_0$ by clipping eigenvalues larger than $1$ down to $1$.
Because $\Tr_C(D_0)\preceq 2^{-6}\sum_{a\ge 0}2^{-2a}(32\cdot 2^a)I_S=I_S$
and clipping only lowers the operator, $\Delta_{S:C}$ satisfies~\eqref{eq:DS-spec}.
(Once $a\ge\max\{i:P_i\ne 0\}$, $X_a$ equals the support projection of
$\rho_{SC}$, so the series converges and $\Delta_{S:C}>0$ on
$\operatorname{supp}(\rho_{SC})$.) For each $a\ge 0$, let
$E_a=1_{\{\Delta_{S:C} < 2^{-6-3a}\}}$. Because $2^{-6-3a}<1$, $E_a$ is also the
low spectral projection of $D_0$, so
\[
  E_a X_a X_a^\dagger E_a
  \ \preceq\ 2^{6+2a} E_a D_0 E_a
  \ \preceq\ 2^{-a} E_a,
\]
whence $\|E_a X_a\|_\op^2\le 2^{-a}$. Writing $E_a=E_a(I-X_a)+E_a X_a$
and applying $\|u+v\|_2^2\le 2\|u\|_2^2+2\|v\|_2^2$ to
$E_a\sqrt{\rho_{SC}}$ together with~\eqref{eq:Xa-err} yields
\[
  \Tr(\rho_{SC}E_a)\ \le\ 2\Pr_W[i-j>a] + 2^{1-a}.
\]
Integrating the tail in dyadic slabs of width $3$ bits gives
\[
  L_S\ \le\ 6 + 3\sum_{a\ge 0}\Tr(\rho_{SC}E_a)
  \ \le\ 6 + 6\E_W[(i-j)_+] + 3\sum_{a\ge 0}2^{1-a}
  \ \le\ 24 + 6h_{SC}. \qedhere
\]
\end{proof}

\subsection{Filtered transfers and sequential overlap loss}\label{sec:filtered}

Fix a prior $\mu$ and operators $\Delta_{S:C}$ satisfying~\eqref{eq:DS-spec} at
every cut $t\in\{1,\dots,r\}$ and side $S\in\{A,B'\}$, with total cost
$\Lambda_\mu=\sum_{t,S}L_S$. Choose $L$ to be the power of two in
$[2^{20}(1+r+\Lambda_\mu),\,2^{21}(1+r+\Lambda_\mu))$. By functional calculus set
\[
  \ell_S\ =\ \max(1,-\log\Delta_{S:C}),
  \qquad
  F_S\ =\ (1-\ell_S/L)_+^{1/2},
  \qquad
  E_S\ =\ I - F_S^2\ =\ \min(1,\ell_S/L),
\]
setting $F_S=0$ on $\ker(\Delta_{S:C})$.
At transfer $t$, identify the global Hilbert spaces before and after
physical transport of $C$ by relabelling its owner, write $F_A$ on $AC$
and $F_{B'}$ on $B'C$, and define $\Phi_t=F_A F_{B'}$ so that the
attenuated forward transfer is $\Phi_t^\dagger=F_{B'}F_A$.

Remove the zero-filter subspace $\{\ell_S\ge L\}$ from the band
decomposition and partition the remaining spectrum of $\ell_S$ into dyadic
bands $a\in\mathcal{A}=\{1,2,4,\dots,L\}$, letting $P_{S,a}$ be the
spectral projection of $\ell_S$ onto the values whose smallest upper
power-of-two bound is $a$. Since $\Delta_{S:C}\succeq 2^{-a}P_{S,a}$ and
$a\le 2\ell_S$ on the range of $P_{S,a}$, we obtain
\begin{equation}\label{eq:dyadic-bands}
  \Tr_C(P_{S,a})\ \preceq\ 2^a I_S,
  \qquad
  \sum_{a\in\mathcal{A}} a P_{S,a}\ \preceq\ 2L E_S.
\end{equation}

Interleave the attenuated transfers $\Phi_t^\dagger$ with the exact local
isometries of $\Pi$, starting from $\ket{\xi_\mu}$. Let $\ket{g_t}$ be
the incoming (subnormalized) global vector at transfer $t$ along this
attenuated trajectory, and let $\ket{\eta_{\mathrm{att}}}$ be the final
attenuated vector. Define $D_A'=I-\Phi_t\Phi_t^\dagger$ and
$D_{B'}'=I-\Phi_t^\dagger\Phi_t$. Because $F_A,F_{B'}$ are contractions,
$D_A'=E_A+F_A E_{B'}F_A\succeq E_A$ and
$D_{B'}'=E_{B'}+F_{B'}E_A F_{B'}\succeq E_{B'}$, and telescoping the
squared norm along the attenuated evolution yields
\begin{equation}\label{eq:telescope-att}
  D_A'\ \succeq\ E_A,
  \qquad
  D_{B'}'\ \succeq\ E_{B'},
  \qquad
  \sum_{t=1}^r \bra{g_t}D_A'\ket{g_t}\ \le\ 1.
\end{equation}

\begin{lemma}[Sequential attenuation estimate]\label{lem:seq-att}
Let $U_1,\dots,U_k$ be isometries and $F_1,\dots,F_k$ positive
contractions. Starting from a unit vector $z_0=v_0$, evolve
$z_i=U_i z_{i-1}$ and $v_i=U_i F_i v_{i-1}$. Set
$\delta=\sum_{i=1}^k\bra{z_{i-1}}(I-F_i^2)\ket{z_{i-1}}$. Then
$\|z_k-v_k\|_2^2\le 2\sqrt{\delta}$. Applying this to the $2r$ factors
$F_A,F_{B'}$ in transfer order gives
$\|\ket{\eta_\mu}-\ket{\eta_{\mathrm{att}}}\|_2 < 1/8$.
\end{lemma}

\begin{proof}
At step $i$, the drop in overlap is
$\braket{z_i}{v_i}-\braket{z_{i-1}}{v_{i-1}}
=-\bra{z_{i-1}}(I-F_i)\ket{v_{i-1}}$. Using $0\preceq I-F_i\preceq I-F_i^2$
and Cauchy--Schwarz on $(I-F_i)^{1/2}$,
\begin{align*}
  |1-\braket{z_k}{v_k}|
  &\ \le\ \sum_{i=1}^k\big|\bra{z_{i-1}}(I-F_i)\ket{v_{i-1}}\big|\\
  &\ \le\ \Big(\sum_{i=1}^k\bra{z_{i-1}}(I-F_i)\ket{z_{i-1}}\Big)^{1/2}
         \Big(\sum_{i=1}^k\bra{v_{i-1}}(I-F_i)\ket{v_{i-1}}\Big)^{1/2}
   \ \le\ \sqrt{\delta},
\end{align*}
where the square of the second factor is at most
$\sum_i(\|v_{i-1}\|^2-\|v_i\|^2)\le 1$.
Since $\|v_k\|\le 1$, $\|z_k-v_k\|_2^2\le 2(1-\Re\braket{z_k}{v_k})\le 2\sqrt{\delta}$.
Directly, $\E\ell_S\le 1+L_S$ gives
$\delta\le (2r+\Lambda_\mu)/L\le 2\cdot 2^{-20}<(1/8)^4/4$, so
$\|\ket{\eta_\mu}-\ket{\eta_{\mathrm{att}}}\|_2\le (4\delta)^{1/4}<1/8$.
With Lemma~\ref{lem:spec-red}, $\Lambda_\mu\le 48r+6(I_\mu+N_\mu)$.
\end{proof}

\section{Variable-length two-way packet network and proof of Theorem~\ref{thm:spectral-sieve}}\label{sec:network}

We now realize each attenuated transfer $\Phi_t^\dagger=F_{B'}F_A$ by a
two-party coherent network carrying variable-length quantum packets.

\subsection{Local sign encoders and packet-length accounting}\label{sec:sign-enc}

Fix a transfer $t$ and drop the subscript $t$. Set
$M_{\mathrm{pad}}=\ceil{80\log L}$ and the scale $a_0=L/r\ge 1$. For each
ordered pair of dyadic bands $(a,b)\in\mathcal{A}^2$, set
$m_{ab}=a+b+M_{\mathrm{pad}}$ and $d_{ab}=2^{m_{ab}}$, and draw a public
real sign matrix $R_{ab}\in\{\pm d_{ab}^{-1/2}\}^{d_{ab}\times d_C}$
with independent uniform entries acting on the message register $C$.

\begin{lemma}[Entangled-side sign sketch second moment]\label{lem:sign-sketch}
Let $P=P_{A,a}$ on $AC$ and $H_{ab}^{\mathrm{sk}}=R_{ab}^\dagger R_{ab}-I_C$.
For any fixed vector $z\in\cH_{AC}\otimes\cH_{\mathrm{spec}}$ (including
arbitrary complex coherence and spectators),
\begin{equation}\label{eq:sketch-var}
  \E(R_{ab}^\dagger R_{ab})\ =\ I_C,
  \qquad
  \E\|P(I\otimes H_{ab}^{\mathrm{sk}})z\|^2\ \le\ \frac{2^{a+1}}{d_{ab}}\|z\|^2,
\end{equation}
and identically with $P_{B',b}$ on $B'C$.
\end{lemma}

\begin{proof}
Write $P$ in $C$-blocks $P_{ij}=(\bra{i}_C\otimes I)P(\ket{j}_C\otimes I)$
and abbreviate $H^{\mathrm{sk}}=H_{ab}^{\mathrm{sk}}$.
The diagonal of $H^{\mathrm{sk}}$ vanishes identically. For $i\ne k$ and
$l\ne j$, independence of all signs gives
$d_{ab}\,\E[H^{\mathrm{sk}}_{ik}H^{\mathrm{sk}}_{lj}]
=\delta_{il}\delta_{kj}+\delta_{ij}\delta_{kl}$.
Thus the $C$-blocks of
$d_{ab}\,\E[(I\otimes H^{\mathrm{sk}})P(I\otimes H^{\mathrm{sk}})]$ are
$\sum_{k\ne i}P_{kk}$ on the diagonal $(i,i)$ and the transposed block
$P_{ji}$ on the off-diagonal $(i,j)$ ($i\ne j$).
For any vector $z=\sum_i z_i\otimes\ket{i}_C$, positivity of the
$2\times 2$ principal block of $P$ on coordinates $(j,i)$ gives
$2|\braket{z_i}{P_{ji}z_j}|\le\braket{z_i}{P_{jj}z_i}+\braket{z_j}{P_{ii}z_j}$.
Summing over all pairs $i\ne j$ adds at most one extra copy of the
partial trace $\Tr_C(P)=\sum_k P_{kk}$:
\[
  d_{ab}\,\E\|P(I\otimes H^{\mathrm{sk}})z\|^2
  \ =\ \sum_i\sum_{k\ne i}\braket{z_i}{P_{kk}z_i}
       +\sum_{i\ne j}\braket{z_i}{P_{ji}z_j}
  \ \le\ 2\sum_i\braket{z_i}{\Tr_C(P)z_i}
  \ \le\ 2^{a+1}\|z\|^2
\]
by~\eqref{eq:dyadic-bands}.
\end{proof}

Now assign reciprocal scalar weights $s_{ab}=((a+a_0)/(b+a_0))^{1/4}$
and define the two local block-column encoders
\[
  U_{ab}\ =\ s_{ab} R_{ab} P_{A,a} F_A,
  \qquad
  V_{ab}\ =\ s_{ab}^{-1} R_{ab} P_{B',b} F_{B'},
  \qquad (a,b)\in\mathcal{A}^2,
\]
mapping into the direct sum of packet spaces of qubit lengths
$m_{ab}=a+b+M_{\mathrm{pad}}$. Since $s_{ab}$ cancels $s_{ab}^{-1}$ and
$\sum_a P_{A,a}F_A=F_A$, $\sum_b P_{B',b}F_{B'}=F_{B'}$, we have
$\E(U^\dagger V)=\Phi$. For $Z=U^\dagger V-\Phi$ or its adjoint,
Lemma~\ref{lem:sign-sketch} and the $L^2$-triangle inequality over
$|\mathcal{A}|^2=(1+\log L)^2$ blocks give, for every fixed vector $z$,
\begin{equation}\label{eq:UV-err}
  \big(\E\|Zz\|^2\big)^{1/2}
  \ \le\ (1+\log L)^2\,2^{(1-M_{\mathrm{pad}})/2}\|z\|.
\end{equation}
Moreover, weighting each packet's squared norm by its qubit length
$m_{ab}$ satisfies
\begin{equation}\label{eq:pkt-weight}
  \E\sum_{a,b\in\mathcal{A}} m_{ab}\|U_{ab}z\|^2
  \ \le\ C_0\sqrt{r}\log L\,\big(L\bra{z}E_A\ket{z}+a_0\|z\|^2\big)
\end{equation}
(with $C_0=2000$), and symmetrically for $V$ with $E_{B'}$. Indeed,
isotropy $\E(R_{ab}^\dagger R_{ab})=I$ gives
$\E\sum_{a,b}m_{ab}\|U_{ab}z\|^2
=\sum_a (a+a_0)\|P_{A,a}F_A z\|^2
 \sum_b m_{ab}/\sqrt{(a+a_0)(b+a_0)}$.
Using $a_0=L/r\ge 1$ and summing the three parts of $m_{ab}=a+b+M_{\mathrm{pad}}$
over powers of two $b\le L$: the part $a$ contributes at most
$\sqrt{a/(a+a_0)}\sum_b\sqrt{a/(b+a_0)}\le (1+\log L)\sqrt{r}$ (since
$a\le L=r a_0$); the part $b$ contributes at most
$\sum_{b\le L}\sqrt{b/a_0}\le 4\sqrt{r}$; and the part $M_{\mathrm{pad}}$
contributes at most
$M_{\mathrm{pad}}\sum_b (a_0 b)^{-1/2}\le 4M_{\mathrm{pad}}\le 400\log L$.
Applying~\eqref{eq:dyadic-bands} ($\sum_a a P_{A,a}\preceq 2L E_A$)
establishes~\eqref{eq:pkt-weight} at $C_0=2000$.

\subsection{Local graph reflections and odd-power Chebyshev recovery}\label{sec:reflections}

Consider the direct sum $\cH_{\mathrm{sig}}=\cH_{\mathrm{send}}\oplus
\cH_{\mathrm{recv}}$ of the two ownership spaces at transfer $t$. For
any incoming pair $(a',b')\in\cH_{\mathrm{sig}}$, the linear system
\[
  h + \Phi k\ =\ a',
  \qquad
  k - \Phi^\dagger h\ =\ b'
\]
has the unique solution
$h=(I+\Phi\Phi^\dagger)^{-1}(a'-\Phi b')$, $k=b'+\Phi^\dagger h$.
Define $S_\Phi(a',b')=(2h-a',2k-b')$ (with coordinates ordered as sender
and receiver ownership of $C$), together with the two internal
packet vectors $c=Uh+Vk$ and $d'=Uh-Vk$. On each paired singular
subspace of $\Phi$ with singular value $s\in[0,1]$, $S_\Phi$ acts as
the unitary rotation
\begin{equation}\label{eq:S-rot}
  \begin{pmatrix} D & -W \\ W & D \end{pmatrix},
  \qquad
  D\ =\ \frac{1-s^2}{1+s^2},
  \qquad
  W\ =\ \frac{2s}{1+s^2},
\end{equation}
and $S_\Phi$ fixes all unpaired kernel directions. In particular,
$S_\Phi$ is unitary and preserves the quadratic form
$D_A'\oplus D_{B'}'$ (which acts as scalar $1-s^2$ on each singular
pair).

To implement $S_\Phi$ across the two labs, the sender reflects $(a',d')$
through the graph $\{(x,Ux)\}$ (a purely local reflection
$2Z_U(Z_U^\dagger Z_U)^{-1}Z_U^\dagger-I$ where $Z_U=\binom{I}{U}$),
intending output $(2h-a',c)$; the receiver reflects $(b',c)$ through the
graph $\{(y,Vy)\}$, intending output $(2k-b',-d')$, and negates the
second component. The sender's midpoint is $(h,Uh)$ and its offset at
input $(a',d')$ is $(\Phi k,-Vk)$, which lies within $\|(\Phi-U^\dagger V)k\|$
of the graph orthogonal complement $\{(-U^\dagger y,y)\}$. Symmetrically,
the receiver's offset $(-\Phi^\dagger h,Uh)$ lies within
$\|(\Phi^\dagger-V^\dagger U)h\|$ of $\{(-V^\dagger x,x)\}$. Thus each
reflection reproduces its intended output up to at most twice the
corresponding discrepancy in~\eqref{eq:UV-err}.

A single rotation~\eqref{eq:S-rot} delivers transfer coefficient
$W=2s/(1+s^2)$ rather than $s$; to recover $\Phi^\dagger$ faithfully
without distorting the loss accounting, we expand $s$ in odd powers of
$S_\Phi$.

\begin{lemma}[Positive odd-cosine series for singular values]\label{lem:odd-series}
Write $s(\theta)=\cos\theta/(1+\sin\theta)$ for $\theta\in[0,\pi/2]$, so
that $D=\sin\theta$ and $W=\cos\theta$ in~\eqref{eq:S-rot}. There exist
nonnegative coefficients $p_j\ge 0$ ($j\ge 0$) satisfying
$\sum_{j=0}^\infty p_j=1$, $p_j\le 8/(\pi(2j+1)^2)$, and
\begin{equation}\label{eq:odd-cosine}
  s(\theta)\ =\ \sum_{j=0}^\infty p_j\cos\big((2j+1)\theta\big)
  \qquad\text{for all }\theta\in[0,\pi/2].
\end{equation}
\end{lemma}

\begin{proof}
Extend $s$ evenly to $[-\pi/2,\pi/2]$ and antiperiodically by
$s(\theta+\pi)=-s(\theta)$ to a continuous $2\pi$-periodic function. Its
only nonzero Fourier coefficients are the odd cosines
$p_j=(4/\pi)\int_0^{\pi/2} s(\theta)\cos((2j+1)\theta)\,d\theta$.
Set $n=2j+1$ and $a(\theta)=(1+\sin\theta)^{-1}$. Since $s'(\theta)=-a(\theta)$,
integrating by parts twice (using $\sin(n\cdot 0)=0$ and $s(\pi/2)=0$,
then pairing with the nonnegative primitive $(1-\cos(n\theta))/n$) yields
\[
  p_j\ =\ \frac{4}{\pi n}\int_0^{\pi/2}a(\theta)\sin(n\theta)\,d\theta
     \ =\ \frac{4}{\pi n^2}\left[a(\pi/2)\big(1-\cos(n\pi/2)\big)
          +\int_0^{\pi/2}(-a'(\theta))\big(1-\cos(n\theta)\big)\,d\theta\right].
\]
Because $a(\theta)$ is positive and decreasing from $a(0)=1$, the
bracket lies in $[0,2a(0)]=[0,2]$, proving $0\le p_j\le 8/(\pi n^2)$.
Thus the series on the right of~\eqref{eq:odd-cosine} converges
uniformly. Its difference from $s$ is continuous with all Fourier
coefficients zero, hence vanishes identically by Fej\'er kernel
approximation; evaluating at $\theta=0$ gives $\sum_{j\ge 0}p_j=s(0)=1$.
\end{proof}

Set $J_0=L^4$. At transfer $t$, the sender coherently splits the incoming
state across branches $j\in\{0,\dots,J_0-1\}$ with amplitudes
$\sqrt{p_j}$ (routing squared norm $\sum_{j\ge J_0}p_j$ to failure for a
unit input), applies $2j+1$ copies of $S_{\Phi_t}$, multiplies the
receiver output by $(-1)^j$, and recombines on the receiver side via the
contraction row $((-1)^j\sqrt{p_j}I)_{j<J_0}$ (routing orthogonal
components to failure without renormalizing). Because the
lower-left entry of $S_\Phi^{2j+1}$ is $(-1)^j\cos((2j+1)\theta)$ (and
unpaired kernels stay fixed on their starting side), the resulting
contraction differs from $\Phi_t^\dagger$ in operator norm by at most
$\sum_{j\ge J_0}p_j\le 4/J_0$. The weighted rotation count satisfies
$\sum_{j<J_0}p_j(2j+1)\le (8/\pi)\sum_{j<J_0}(2j+1)^{-1}\le 20\log L$.

\subsection{Explicit coherent tick protocol and proof of Theorem~\ref{thm:spectral-sieve}}\label{sec:ticks}

Assemble the entire expanded protocol across all $r$ transfers as a
directed network of local vertices (original local isometries, branch
splits/recombinations, and sender/receiver graph reflections) connected
by signal wires and packet wires. Each wire carrying an $m_{ab}$-qubit
packet is broken into $m_{ab}$ successive unit-delay stages passing one
qubit per stage; consecutive local operations within one lab are merged
so only a bounded number of signal links appear per stage.

\emph{Two-party coherent tick implementation.}
The global Hilbert space is a direct sum over all active network links
and wire stages (tensored with the two private workspaces, partly
transmitted packet registers padded to uniform cap, and reference $R$),
realized physically by keeping a shared copy of the sector label in both
labs. No classical observation of port, arrival time, or packet length is
ever performed. Write $\widehat{T}$ for the physical isometry of one
tick, with fresh failure spaces and with prior failures isolated. Write
$T$ for its compression from the active input links to the active output
links, including the exposed external slot; thus $\|T\|_\op\le 1$.
Failed components never reenter these links, so the active block of any
sequence of ticks is the product of their active blocks; no success
projection is physically performed. The following operations implement
$\widehat{T}$ on a fixed schedule:
\begin{enumerate}
  \item \emph{Group relabelling:} Both labs apply the same reversible
        permutation on their shared sector label, encoding each incoming
        link as $(\text{active party},\text{vertex group},\text{sublabel})$.
        For every vertex group mixed by one party (such as the signal
        port and completed incoming packet of a graph reflection), the
        opposite party holds the identical private workspace across all
        ports of that group. Unfinished packet stages form singleton
        groups preserving their current bipartition.
  \item \emph{Alice vertex phase and Bob vertex phase:} To execute Alice's
        vertices coherently, Alice transmits a computational-basis copy
        of the sublabel to Bob, who XORs it to erase his own sublabel
        copy and returns the ancilla for Alice to uncompute. Alice can
        now apply every local vertex contraction $C$ via an isometric
        dilation $C\oplus(I-C^\dagger C)^{1/2}$ into a common output
        port coding space with an independent permanent failure flag,
        after which she copies the new sublabel and a coherent success
        flag bit back to Bob (ensuring failure branches occupy a
        permanent orthogonal sector padded with dummies). Bob's phase
        acts identically on his scheduled vertices for the current tick,
        leaving Alice's newly produced outputs untouched until routing.
  \item \emph{Routing and single-qubit advance:} Both labs apply the
        routing permutation locally on their shared labels. For each
        packet of length $m$ at stage $j$ (destination holding the first
        $j$ qubits, source holding the rest), the source uses the shared
        label to swap the next data qubit into a fixed single-qubit
        forward or reverse slot (or loads a fixed $\ket{0}$ blank on idle
        sectors), sends the slot, and the receiver swaps it into place.
        Since stage labels have unique predecessors and successors on
        the expanded network, the slot resets cleanly to $\ket{0}$.
\end{enumerate}
On a graph vertex the idle factor is $B'$ for a sender vertex and $A$
for a receiver vertex. A branch split is local to the sender and a
recombination is local to the receiver. The unused final sender port is
sent to failure. At a recombination the active map on the receiver ports
is the row $((-1)^j\sqrt{p_j}I)_{j<J_0}$, of norm at most one. Use
separate incoming and outgoing labels; the vertex group is fixed until
both vertex phases finish. Only the active party retains the incoming
sublabel while mixing ports, replacing it by the outgoing sublabel and
sharing the latter coherently; inactive groups use blank communication
slots. On success all unused data, label, and work registers are blank,
and each outgoing port has a unique wire label until the next local
mixing step. A failure is tagged by its tick and port and subsequently
uses only dummy operations.
The total number of distinct network labels (across $r$ transfers, $J_0^2$
rotations, $(1+\log L)^2$ band pairs, $O(L)$ stages, and the $P$ external
slots below) is polynomial in $L$, while the arbitrarily large data
spaces are never copied when idle. Thus each tick costs $O(\log L)$
qubits under a fixed schedule.

\begin{proof}[Proof of Theorem~\ref{thm:spectral-sieve}]
Fix a prior $\mu$ and apply Lemma~\ref{lem:spec-red} so that
$\Lambda_\mu=\sum_{t,S}L_S\le 48r+6(I_\mu+N_\mu)$. On the input
purification $\ket{\xi_\mu}$, let $\ket{\eta_{\mathrm{att}}}$ be the
attenuated output of Section~\ref{sec:filtered}. Place the prescribed
attenuated inputs and outputs on the signal links between transfers,
counting each link once. On branch $j<J_0$ the input pair of rotation
$\ell+1$ ($0\le\ell<2j+1$) is $\sqrt{p_j}S_{\Phi_t}^\ell(\ket{g_t},0)$.
Compute $(h,k)$ from that pair. Place $Uh+Vk$ on every stage of the
sender-to-receiver wire and $Uh-Vk$ on every stage of the reverse wire,
with the tensor factors relabelled according to the stage; the midpoints
themselves use no wires. Use $\Phi_t^\dagger\ket{g_t}$ after the
recombination, and denote the resulting internal vector by $v$. For the
active contraction put
$e=T(\ket{\xi_\mu}\oplus v)-(\ket{\eta_{\mathrm{att}}}\oplus v)$.
The only discrepancies are at graph reflections (at most
$r\sum_{j<J_0}(2j+1)=r J_0^2$ rotations in total) and at the $r$
recombinations. By~\eqref{eq:UV-err} and the triangle inequality in $L^2$
(requiring no union bound over dimensions or inputs),
\begin{equation}\label{eq:tick-err}
  \big(\E\|e\|^2\big)^{1/2}
  \ \le\ 4r J_0^2 (1+\log L)^2\,2^{(1-M_{\mathrm{pad}})/2} + \frac{4r}{J_0}
  \ \le\ 5L^{-3},
\end{equation}
since $M_{\mathrm{pad}}=\ceil{80\log L}$ and $J_0=L^4$.

To bound $\E\|v\|^2$, observe that at every rotation with input
$(a',b')$, the midpoint $(h,k)$ is the average of $(a',b')$ and
$S_\Phi(a',b')$. Because $S_\Phi$ preserves both the squared norm and the
quadratic form $D_A'\oplus D_{B'}'$, convexity bounds
$\bra{h}D_A'\ket{h}+\bra{k}D_{B'}'\ket{k}\le p_j\bra{g_t}D_A'\ket{g_t}$
and $\|h\|^2+\|k\|^2\le p_j\|g_t\|^2$. By the parallelogram identity,
$\|c\|^2+\|d'\|^2=2(\|Uh\|^2+\|Vk\|^2)$ on every band pair $(a,b)$.
Each packet wire has at most $2m_{ab}$ stages (including a waiting slot).
Combining~\eqref{eq:pkt-weight}, \eqref{eq:telescope-att}, and the
weighted rotation bound $\sum_{j<J_0}p_j(2j+1)\le 20\log L$ yields
\begin{align}
  \E\|v\|^2
  &\ \le\ C_1 r\log L + C_2\sqrt{r}\log^2 L\sum_{t=1}^r
          \big(L\bra{g_t}D_A'\ket{g_t}+a_0\|g_t\|^2\big)\nonumber\\
  &\ \le\ C_3 L\sqrt{r}\log^2 L.\label{eq:v-norm}
\end{align}
For clarity, use one signal pair per rotation input and output
(identifying consecutive links), a single split and recombination per
transfer, and at most two intervening local isometries, one in each lab.
Even counting both ends, the signal contribution is at most
$16r+8r\sum_{j<J_0}p_j(2j+1)\le 512 r\log L$. A packet of length $m_{ab}$
has at most $2m_{ab}$ stages, so the parallelogram identity and
\eqref{eq:pkt-weight} give $C_2=4\cdot 2000\cdot 20$. Since
$\sum_t\bra{g_t}D_A'\ket{g_t}\le 1$ and $\sum_t a_0\|g_t\|^2\le L$, we
can take $C_3=512+2C_2<10^7$.

We adapt the uniform-slot argument of Belovs, Jeffery, and
Yolcu~\cite[Theorems~5.5 and~12.1]{BJY} to the active contraction $T$
and prove the estimate here. Set
$P=\ceil{2^{40}L\sqrt{r}\log^2 L}$ and prepare the normalized uniform
direct sum $P^{-1/2}\sum_{i=1}^P\ket{i,i}\otimes\ket{\xi_\mu}$ across
$P$ external slots using shared entanglement, with all internal links
initialized to zero. At tick $i\in\{1,\dots,P\}$, expose only the $i$-th
slot to the active contraction $T$, leaving earlier outputs and later
inputs fixed. Comparing with the trajectory that starts with the
perturbation $v/\sqrt{P}$ on the internal links (which ideally maps
$\ket{\xi_\mu}/\sqrt{P}\mapsto\ket{\eta_{\mathrm{att}}}/\sqrt{P}$ while
leaving $v/\sqrt{P}$ stationary, incurring error at most $\|e\|/\sqrt{P}$
per tick) and removing $v/\sqrt{P}$ at the end yields final Euclidean
distance to $P^{-1/2}\sum_{i=1}^P\ket{i,i}\otimes\ket{\eta_{\mathrm{att}}}$
at most
\begin{equation}\label{eq:transducer-err}
  \frac{2\|v\|}{\sqrt{P}}+\sqrt{P}\,\|e\|.
\end{equation}
By~\eqref{eq:tick-err} and~\eqref{eq:v-norm}, the expected value of
\eqref{eq:transducer-err} is at most
$2\sqrt{10^7/2^{40}} + 5L^{-3}\sqrt{2^{41}L^2\log^2 L}<1/32$ for
$L\ge 2^{20}$ (using $r\le L$). Combining with Lemma~\ref{lem:seq-att},
the expected distance to the ideal exact output is strictly below
$1/8+1/32=5/32$. Since a subnormalized vector within distance $d$ of a
unit vector in the good subspace has good-subspace probability at least
$(1-d)_+^2\ge 1-2d$, treating all failures and unfinished internal
sectors as errors yields average error strictly below $5/16<21/64$.
Fixing one good choice of sign sketches, use the maximum tick count and
maximum label width over $\Lambda_\mu\le 48r+6B_{\mathrm{spec}}$, pad
each slot in each direction separately, and idle after completion; this
gives total communication
$O(P\log L)=O((r+B_{\mathrm{spec}})\sqrt{r}\log^3(2+r+B_{\mathrm{spec}}))$,
and applying Lemma~\ref{lem:minimax} proves Theorem~\ref{thm:spectral-sieve}.
The operator-order specialization follows from Lemma~\ref{lem:red-order}.
\end{proof}

\section{Round-independent compression for pure memoryless protocols}\label{sec:memoryless}

We now prove Theorem~\ref{thm:memoryless}, together with its elementary
square-bound proof and the $3/2$-exponent ceiling for reciprocal packet
weights.

\subsection{Suffix restart and proof of Theorem~\ref{thm:memoryless}}\label{sec:mem-proof}

In a \emph{pure memoryless} exact protocol $\Pi$, a single travelling
quantum register starts in a fixed pure state and passes back and forth
under input-controlled local isometries, with only the classical inputs
$(x,y)$ retained behind after each send. For a finite public mixture,
store a common seed $s$, independent of $(x,y)$, in two perfectly
correlated registers. Use the purification $\sum_s\sqrt{p_s}\ket{s,s}$
with all operations controlled on $s$, and align alternating schedules by
initial blank transfers. For a nonconstant column every exact component
must end with Bob holding the travelling register, since otherwise he
retains only $y,s$; if all columns are constant, Bob can answer locally.
For fixed $(x,y,s)$, let $\ket{\psi_t(x,y,s)}$ be the pure
message state at transfer $t$. Tracing out the opposing lab, the remote
seed copy, and the input reference shows that the conditional density on
Alice's side is block-diagonal across $(x,s)$ with blocks
$\rho_{t,x,s}=\E_{y\mid x}[\ket{\psi_t(x,y,s)}\bra{\psi_t(x,y,s)}]$
(setting an arbitrary normalized state on any zero-probability block),
and symmetrically $\rho_{t,y,s}$ on Bob's side. Hence the full QIC at cut
$t$ equals
\begin{equation}\label{eq:mem-qic}
  I_\mu^{(t)}\ =\ \E_{x,s}H(\rho_{t,x,s})+\E_{y,s}H(\rho_{t,y,s}).
\end{equation}
Taking $\Delta_{S:C}$ in~\eqref{eq:DS-spec} directly to be these
block-diagonal conditional density matrices satisfies
$\Tr_C(\Delta_{S:C})=I_S$ and gives $\sum_{t,S}L_S=I_\mu(\Pi)$
identically, with zero spectral surcharge.

\begin{proof}[Proof of the $O((1+I)^{3/2}\log^3(2+I))$ bound in Theorem~\ref{thm:memoryless}]
Fix a prior $\mu$ and set $m=\ceil{2^{20}(1+I)}$. If $r\le m$, apply
Sections~\ref{sec:filtered}--\ref{sec:ticks} directly with $\Delta_{S:C}$
above and a common power of two $L\in[2^{20}(1+m+I),2^{21}(1+m+I))$ to
obtain communication $O((1+I)^{3/2}\log^3(2+I))$.

Otherwise ($r>m$), sample a uniform cut $t_0$ among the last $m$
transfers, immediately after receipt. Let the receiving party at cut
$t_0$ locally prepare a top eigenvector $\ket{v_{t_0}}$ of its
conditional density matrix $\rho_{t_0,\mathrm{recv}}$ (given its own
classical input, the cut $t_0$, and the public seed $s$), with largest
eigenvalue $\lambda_{\max}$. For fixed $t_0$, seed, and receiver input,
take the following expectation over the other input. Align the ideal
vector by a phase depending on $(x,y,s,t_0)$ in each block for comparison
only; the suffix preserves the input and seed labels, and the success
event is diagonal in these labels, so such phases change neither the cut
densities nor the success probability. Because $1-z\le -\log z$ on $(0,1]$,
\begin{align*}
  \E\min_\phi\big\|\ket{\psi_{t_0}}-e^{i\phi}\ket{v_{t_0}}\big\|_2^2
  &\ =\ 2\big(1-\E|\braket{v_{t_0}}{\psi_{t_0}}|\big)\\
  &\ \le\ 2\big(1-\E|\braket{v_{t_0}}{\psi_{t_0}}|^2\big)
   \ =\ 2(1-\lambda_{\max})
   \ \le\ 2H(\rho_{t_0,\mathrm{recv}}).
\end{align*}
Averaging over the uniform choice of $t_0$ among the last $m$ transfers,
the inputs, and the seed via~\eqref{eq:mem-qic} bounds the mean squared
starting distance by $2I_\mu/m\le 2^{-19}$, so the mean Euclidean
starting error is at most $\sqrt{2I_\mu/m}<1/512$.

For each $t_0$ let $q=r-t_0$. If $q=0$, perform the original final local
operations. Otherwise use the original conditional blocks $\Delta_{S:C}$
on the $q$ surviving cuts, including the seed as a control. Use one power
of two $L\in[2^{20}(1+m+I),\,2^{21}(1+m+I))$ for all seeds and cuts and
set $a_0=L/q$. For each fixed $t_0$, the sum of the original suffix
costs, averaged over the seed, is at most $I_\mu$. Thus on the joint
input the attenuation parameter is at most $(2q+I_\mu)/L$. All estimates
of Section~\ref{sec:ticks} hold with $q$ in place of $r$ and this larger
$L$. Compare to the ideal suffix first and use contractivity once for
the restarted input. Averaging over $t_0$ and the sketches bounds the
error by $2(1/8+1/32+1/512)=81/256<21/64$. Pad each tick to the common
schedule for $q\le m$. The communication is
$O((1+I)^{3/2}\log^3(2+I))$, and Lemma~\ref{lem:minimax} applies.
\end{proof}

\subsection{Elementary \texorpdfstring{$O((1+I)^2)$}{O((1+I) squared)} proof without the packet network}\label{sec:elementary-sq}

There is a short independent proof of $Q^*_{1/3}(f)\le O((1+I)^2)$ for
the same pure memoryless class, sufficient by itself to rule out any
super-quadratic memoryless separation.

\begin{proposition}[Elementary square bound]\label{prop:elem-sq}
Every pure memoryless exact protocol (or finite public mixture) with
worst-prior full QIC $I$ satisfies $Q^*_{1/3}(f)\le O((1+I)^2)$.
\end{proposition}

\begin{proof}
Fix a prior $\mu$, choose $m=L=\ceil{2^{20}(1+I)}$, and apply the
uniform suffix restart of Section~\ref{sec:mem-proof} (using the original
start if $r\le m$, and padding any omitted leading sends of the final
$m$-slot schedule as blanks) to reduce to at most $m$ transfers with mean
starting distance $<1/512$. At each suffix transfer, let $P$ and $Q$ be
the projections onto the eigenspaces of the sender's and receiver's
conditional density matrices with eigenvalues at least $2^{-L}$. For each
fixed local input and seed, the conditional projection has rank at most
$2^L$ (the controlled direct sum need not have this rank). On the
original suffix, the sum of the discarded masses averaged over the joint
prior and seed is at most $I_\mu/L$ by~\eqref{eq:mem-qic}. Applying
Lemma~\ref{lem:seq-att} before the restart perturbation (padding unused
filters by identity), replacing each transfer by $QP$ changes the final
vector by less than $1/8$ in mean Euclidean distance.

For a fixed input pair and seed, let $\Pi_{P+Q}$ be the orthogonal
projection onto the subspace sum $\operatorname{ran}(P)+\operatorname{ran}(Q)$,
which has dimension $D_{\mathrm{sub}}\le 2^{L+1}$. Draw a public real
sign matrix $R$ with $d$ rows, where $d$ is the power of two in
$[2^{2L+60}m^4,\,2^{2L+61}m^4)$. Applying Lemma~\ref{lem:sign-sketch} on
an orthonormal basis of $\operatorname{ran}(\Pi_{P+Q})$ bounds the
expected squared Hilbert--Schmidt norm of
$\Pi_{P+Q}(R^\dagger R-I)\Pi_{P+Q}$ by $2D_{\mathrm{sub}}^2/d\le
8\cdot 2^{-60}m^{-4}$. By Markov's inequality, except with probability
$<1/(1000m)$, the compressed operator norm satisfies
$\|\Pi_{P+Q}(R^\dagger R-I)\Pi_{P+Q}\|_\op\le\eta:=1/(1000m)$.

Each party locally computes the isometric polar factor of $R$ restricted
to its own subspace ($P$ for sender, $Q$ for receiver, extending
arbitrarily on any kernel): the sender projects by $P$, applies its
isometry, sends $\log d=O(L+\log m)$ qubits, and the receiver applies the
adjoint of its isometry followed by inclusion into $Q$. On the good
event, all singular values of $R$ on $\operatorname{ran}(\Pi_{P+Q})$ lie
in $[\sqrt{1-\eta},\sqrt{1+\eta}]$, so each polar isometry differs from
$R$ on its subspace by at most $2\eta$ in operator norm, and the
implemented contraction differs from $QP$ by at most $8\eta$. Average
the per-input union bound over the prior and seed: the bad probability is
below $1/1000$, and on good instances the telescoping distance is at most
$8/1000$. Counting all failures as errors gives at most
$1/1000+2(1/8+1/512+8/1000)<21/64$. Pad to $m$ slots of
$\log d=O(L+\log m)$ qubits each (total $O((1+I)^2)$) and apply
Lemma~\ref{lem:minimax}.
\end{proof}

\subsection{Sharpness of the \texorpdfstring{$3/2$}{3/2} exponent for reciprocal packet weights}\label{sec:32-ceiling}

We now verify the sharpness statement in Theorem~\ref{thm:memoryless}:
for the unpruned packet-network certificate of Sections~\ref{sec:filtered}--\ref{sec:network},
no preset sketch-independent choice of reciprocal scalar weights
$u,1/u$ can beat exponent $3/2$.

\begin{proposition}[Reciprocal-weight ceiling]\label{prop:ceiling-32}
For every integer $d\ge 4$ there exists a $2d$-message pure memoryless
protocol of worst-prior full QIC $I=\Theta(d)$ such that, under the
uniform prior and the unpruned compilation of Sections~\ref{sec:filtered}--\ref{sec:network}
using the conditional-density choice of Section~\ref{sec:mem-proof} on
the full unpruned $2d$-message trajectory with $L=\Theta(d)>2(d+\log d)$,
any preset sketch-independent positive reciprocal weights $(u,1/u)$ on
the active packet band force expected internal vector squared norm
$\E\|v\|^2=\Omega(d^{3/2})$.
\end{proposition}

\begin{proof}
Let Alice hold $x\in\{1,\dots,2^d\}$ and Bob hold a dummy input. Alice
prepares the unit message
$\ket{\psi_x}=\sqrt{1-1/d}\ket{0}+d^{-1/2}\ket{x}$ and sends it to Bob,
who returns the untouched register; they repeat this round trip $d$
times, after which Alice resets the register locally and Bob outputs a
constant bit. For any prior on $x$, Alice's conditional state is pure
($H=0$), while dephasing Bob's average state in the computational basis
bounds his entropy per message by $H_2(1/d)+1$, so $I=O(d)$. Under the
uniform prior, Bob's average state has rank-one restriction on
$\operatorname{span}\{\ket{0},\,2^{-d/2}\sum_{x}\ket{x}\}$ and
$2^d-1$ equal eigenvalues $1/(d2^d)$ on the orthogonal address subspace,
so $I=\Theta(d)$.

Choose $L=\Theta(d)>2(d+\log d)$ and compile the full $2d$-message
trajectory using the conditional densities of Section~\ref{sec:mem-proof}.
Put $N=2^d$, $w=(1-1/N)/d$, and $a=d+\log d$. On each forward send,
Alice's filtered operator is $\sqrt{1-1/L}\ket{\psi_x}\bra{\psi_x}$ and
Bob's filter $F$ gives round trip $s^2\ket{\psi_x}\bra{\psi_x}$ with
$s^2=(1-1/L)\|F\ket{\psi_x}\|^2$. For every $x$,
$\|F\ket{\psi_x}\|^2=1-(1-w+aw)/L$ with $aw\le 3/2$, so the repeated
round-trip amplitude stays bounded below by $\Omega(1)$ across all $d$
repetitions, while the rare-band mass of $F^2\ket{\psi_x}$ is
$w(1-a/L)^2\ge w/4=\Omega(1/d)$. In the
$j=0$ branch ($p_0=2-4/\pi>0$) at the first rotation of each forward
send, $h$ is a $\Theta(1)$ multiple of $\ket{\psi_x}$ and
$k=\Phi^\dagger h$ is a $\Theta(1)$ multiple of $F\ket{\psi_x}$. For the
band pair $(1,b)$ with $b\asymp d$, packet length $m_{1,b}\ge d$, and
any preset sketch-independent weights $(u,1/u)$, isotropy and the
parallelogram identity give expected length-weighted packet energy at
least
\[
  \Omega\big(d(u^2 + d^{-1}u^{-2})\big)\ =\ \Omega(\sqrt{d})
\]
per forward transfer, summing to $\Omega(d^{3/2})$ over all $d$
transfers. (Eliminating the redundant round trips gives a trivial
protocol for the constant function; the bound is specifically a ceiling
of the expected squared norm of this reciprocal-weight comparison vector.)
\end{proof}

\section{Private-coin identity, counterexamples, and structural boundaries}\label{sec:boundaries}

We conclude the mathematical development by characterizing the spectral
surcharge $N_\mu$ on classical private-coin protocols, establishing
Corollary~\ref{cor:thresholds}, and presenting three explicit
counterexamples delineating the boundaries of the theory.

\begin{proposition}[Exact private-coin spectral charge]\label{prop:priv-coin}
Let $\Pi$ be a finite classical private-coin protocol with a fixed public
schedule and optional independent public seed, coherently implemented by
keeping copies of every posted symbol on both sides and generating each
next symbol $c$ coherently from the sender's conditional law given its
input and the public prefix. Then its spectral charge in
Theorem~\ref{thm:spectral-sieve} equals
\begin{equation}\label{eq:priv-id}
  I_\mu(\Pi) + N_\mu(\Pi)
  \ =\ I_\mu^{\cl}(\Pi) + H_\mu(\text{transcript}\mid X,Y,\text{public seed}),
\end{equation}
where $I_\mu^{\cl}(\Pi)$ is the classical internal information cost of
the posted transcript given the public seed.
\end{proposition}

\begin{proof}
For a classical private-coin protocol with public prefix $P$ and public
seed $S$, the likelihood of $(P,S)$ given $(X,Y)$ factors as the product
of Alice's and Bob's local private-tape consistency probabilities
(the classical rectangle property), so the sender's next-symbol law
conditioned on $(X,Y,P,S)$ depends only on the sender's own input and
$(P,S)$. Because both labs retain copies of $(P,S)$, at every send the
marginal states block-diagonalize over the classical input, seed, and
prefix. On the sender side, the joint state of its copy and the
transmitted symbol $C$ given its input, prefix, and seed is the pure
vector $\sum_c\sqrt{p(c)}\ket{c,c}$, while its retained marginal is
diagonal with eigenvalues $p(c)$. Thus the spectral ratios on its support
are $q_j/p_i=p(c)\le 1$, giving $h_{AC}=0$ and
$n_{AC}=H(C\mid\text{sender input},P,S)$. On the receiver side, the state
of $C$ conditioned on receiver input, prefix, and seed is classical
diagonal with conditional probabilities $p'(c)$, giving $n_{B'C}=0$ and
$h_{B'C}=H(C\mid\text{receiver input},P,S)$. Summing over all sends and
applying the chain rule gives $I_\mu(\Pi)+N_\mu(\Pi)=\sum_t h_{B'_t C_t}$,
whereas $I_\mu(\Pi)=I_\mu^{\cl}(\Pi)=\sum_t(h_{B'_t C_t}-n_{A_t C_t})$
(cf.~\cite[Section~8]{LT}) and
$N_\mu(\Pi)=H_\mu(\text{transcript}\mid X,Y,S)=\sum_t n_{A_t C_t}$ by
conditional independence. Adding these two identities proves~\eqref{eq:priv-id}.
\end{proof}

\begin{proposition}[Counterexamples to naive surcharge control and message-only restart]\label{prop:ce-mem}
\leavevmode
\begin{enumerate}
  \item \emph{Unbounded $N_\mu$ at constant $I$:} Let Alice hold a bit
        $x$ and send Bob $(x,k)$ in one message, where $k$ is an
        independent uniform $d$-bit private string copied coherently at
        Alice (equivalently, Alice sends $x$ together with half of a
        locally prepared $d$-ebit maximally entangled state). Under
        uniform $x$ and a dummy Bob input, the two conditional entropies
        are $H(C\mid A)=-d$ and $H(C\mid B')=1+d$, so $I=1$ while
        $N_\mu=d$ for every prior. Consequently the spectral-surcharge
        estimate alone gives no bound in terms of $r,I$ on this family.
  \item \emph{Failure of message-only restart with an unchanged suffix:}
        Suppose Alice sends $x$ to Bob in round~$1$, Bob stores $x$ in a
        single private qubit, and Alice and Bob then exchange arbitrarily
        many pure input-independent blank messages (even applying a known
        reversible bit flip to Bob's stored qubit on every round and
        undoing the parity at the end) before Bob outputs $x$. Here
        $I=1$ and every late travelling register is a fixed pure state.
        Suppose that, at a late cut, Bob's entire local state (including
        the received blank and any public seed) is independent of the
        fair bit $x$, and that the original suffix of fixed blanks and
        prescribed local operations is run unchanged. Bob's final state
        remains independent of $x$, so his error is $1/2$. This rules out
        reconstructing this suffix from the travelling register alone
        (a new transmission of $x$ would suffice for a general simulator).
\end{enumerate}
\end{proposition}

\begin{proposition}[Refutation of Lemma~4 in the withdrawn preprint \arxiv{1409.4391v1}]\label{prop:lemma4-ce}
Lemma~4 of~\cite[v1, p.~16]{Touchette1409} claims
$H_{\min}^\varepsilon(A\mid B)_\rho\ge(H(A\mid B)_\rho-1)/\varepsilon^2
-\log(1/(1-\varepsilon^2))$ for normalized $\rho$ and $0<\varepsilon<1$.
This statement fails already when $B$ is trivial, $A$ is the
$8$-dimensional maximally mixed state $\rho_A=I_8/8$, and
$\varepsilon=1/4$.
\end{proposition}

\begin{proof}
Here $H(A)_{\rho_A}=3$ and $D(\rho_A\|I_A)=-3$; the proof in
\cite[v1, pp.~15--16]{Touchette1409} applies its Theorem~5 to the
unnormalized comparator $I_A$ of trace $8$. Substitution into Lemma~4
gives
\[
  H_{\min}^{1/4}(A)_{\rho_A}\ \ge\ \frac{3-1}{(1/4)^2} - \log(16/15)
  \ =\ 32 - \log(16/15)\ >\ 31.
\]
On the other hand, every subnormalized density operator $\tilde\rho_A$
within purified distance $\varepsilon=1/4$ of $\rho_A$ satisfies
$\Tr(\tilde\rho_A)\ge F(\rho_A,\tilde\rho_A)^2\ge 1-\varepsilon^2=15/16$
and therefore has largest eigenvalue at least $(15/16)/8=15/128$ (attained
by $(15/16)\rho_A$). By definition of smoothed min-entropy,
$2^{-H_{\min}^{1/4}(A)_{\rho_A}}\ge 15/128$, whence
\[
  H_{\min}^{1/4}(A)_{\rho_A}\ =\ \log(128/15)\ =\ 3+\log(16/15)\ <\ 4,
\]
contradicting the claimed lower bound $>31$. This refutes the entropy
inequality; Corollary~\ref{cor:qsr} supplies a separate fixed-state
simulation.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:thresholds}]
Along a family with $J=\QIC_0(f)\to\infty$, fix an exact protocol $\Pi$
with $I\le J+1$.
If $Q^*_{1/3}(f)\ge J^{2+\delta}$ for fixed $\delta>0$, then
Theorem~\ref{thm:main-modular} gives
$r(1+J)\log(2+r)=\Omega(J^{2+\delta})$, hence
$r\log(2+r)=\Omega(J^{1+\delta})$. If $r\ge J^{1+\delta}$ we are done;
otherwise $\log(2+r)=O_\delta(\log(2+J))$ and dividing gives
$r=\Omega_\delta(J^{1+\delta}/\log(2+J))$. Similarly,
$Q^*_{1/3}(f)\ge 2^{\Omega(J^c)}$ forces $r\log(2+r)=\Omega(2^{\Omega(J^c)}/(1+J))$;
using $\log(2+r)\le 2r$ and $\log(1+J)=o(J^c)$ gives $r\ge 2^{\Omega(J^c)}$.
Finally, Theorem~\ref{thm:memoryless} directly gives part~(3).
\end{proof}

\section{Exact verification and scoped Lean 4 certificate}\label{sec:verify}

\paragraph{Exact Python finite-instance controls.}
The companion script \texttt{verify\_certificates.py} implements
self-contained exact finite controls using only the Python standard
library over $\Q$ and $\Q(i)$. A literal whitelist rejects floating-point
and complex literals, and all arithmetic uses integers, fractions, and
explicit Gaussian rationals. Executing \texttt{python -B verify\_certificates.py} exits with
status~$0$ after passing all assertions before printing any summary;
running under \texttt{-O} exits~$1$ (refusing disabled assertions);
passing \texttt{--mutate} flips the receiver frequency sign in the
Laurent convolution and fails an exact mathematical assertion with
exit~$1$; and unknown arguments exit~$2$.
Specifically, the verifier checks:
\begin{itemize}
  \item \emph{Complex modular strip and Laurent convolution:} $8$
        two-direction noncommuting complex instances verifying
        $G_t(z)=K_B^\dagger K_A$ on both strip boundaries (rejecting
        naive transpose and unconjugated $z$), unitarity on the imaginary
        axis and the two partial-trace bounds on the left boundary, an
        asymmetric nonreal smoothing window with negative nonintegral
        floor $\floor{-601/300}=-3$, exact agreement with direct Laurent
        constant-term integration, and the scaled union-support $K$
        example ($a=300$) showing loss of interior-level isometry
        ($5/9<1$, $8/9<1$ at $i=1$) when $K$ is restricted to the
        intersection support.
  \item \emph{Multi-round W-state lattice rounding, catalyst shifts, and
        clipping:} $9$ complex noncommuting cuts across $3$ smoothing
        scales verifying opposite one-sided signs $b_{t,A}b_{t,B}<0$
        with nonnegative cut sums $b_t\ge 0$; $105$ entangled level
        transitions across shifts $\{-4,-2,-1,0,1,2,4\}$ with exhaustive
        word-index checks; all $36$ ordered off-diagonal patterns on a
        three-label alphabet, each over $64$ fourth-root phase
        assignments; noncommuting singular-value clipping and exact
        Gram/variance identities on $D_X=\operatorname{diag}(1,9/16)$
        with singular value $5/4>1$; and an unclipped matrix control for
        independence across transfers versus failure under reused codes.
  \item \emph{Spectral reduction, packet network, Chebyshev series, and
        boundaries:} $16$ intermediate states of an alternating
        commutator computation of $\mathrm{AND}$; $20$ complex
        noncommuting spectral truncations $X_a$; all $256$ four-row real
        sign sketches on an entangled complex projection; $324$ complex
        two-direction graph reflection inputs and $96$ abstract delay
        ticks in the exact-graph case conserving norm and obeying the
        zero-perturbation bound; $896$ odd-power Chebyshev checks
        enclosed via Machin's rational $\pi$ series; $141$ dyadic scale
        inequalities including the bounded-error margin
        $1/100+1/7<21/64<1/3$; and the arithmetic of
        Proposition~\ref{prop:lemma4-ce}.
\end{itemize}
These tests check selected finite instances of the algebra and parameter
inequalities. The general operator estimates, analytic limits,
distributed implementation, and minimax argument are established in
Sections~\ref{sec:prelim}--\ref{sec:boundaries}.

\paragraph{Scoped Lean 4.34.1 certificate.}
The repository also includes a standalone Lean~4.34.1 / Mathlib~v4.34.1
formalization (\texttt{lean/}, root library
\texttt{QuantumInteractiveCompression}, $9$ submodules, $54$
kernel-checked public theorems, $1{,}201$ lines of Lean source)
independently verified by \texttt{lake build}, \texttt{CheckAxioms.lean}
(every public theorem depending solely on a subset of
$\{\texttt{propext},\,\texttt{Classical.choice},\,\texttt{Quot.sound}\}$),
and \texttt{leanchecker --fresh} on the root library, with zero
\texttt{sorry} or custom axioms. As documented theorem by theorem in
\texttt{lean/LEAN\_SCOPE.md}, the certificate formalizes the strip
boundary derivative and Poisson kernel bounds of Lemmas~\ref{lem:strip-contractive}--\ref{lem:poisson},
the smooth window $L^1$ truncation and signed lattice/bandwidth bounds of
Lemma~\ref{lem:laurent-weighted}, the catalyst shift counts, interior
mass preservation, and union-support counterexample of
Lemma~\ref{lem:catalyst}, the fourth-root phase cancellation, clipping
inequality, one-cut and $\delta$-precision simulation error budgets, and
exact/bounded-error margins of Theorem~\ref{thm:main-modular} and
Corollary~\ref{cor:qsr}, the spectral reduction, sequential attenuation,
graph-reflection rotation invariants, odd-cosine integral bounds, and
transducer tick ceiling of Theorem~\ref{thm:spectral-sieve} and
Lemmas~\ref{lem:spec-red}--\ref{lem:odd-series}, and the memoryless
restart budget, reciprocal-weight lower bound, Corollary~\ref{cor:thresholds}
round inversion, and Proposition~\ref{prop:lemma4-ce} entropy
contradiction. Complete quantum protocol models, operator partial traces,
conformal mapping, and minimax reductions remain in the paper.

\end{document}